\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,enumitem,fancyhdr,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage{titlesec}
\usepackage[sort&compress,numbers]{natbib}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!48!black,citecolor=green!38!black,
 urlcolor=blue!48!black,pdftitle={Nearly Work-Efficient Parallel Depth-First Search in Directed Graphs},
 pdfauthor={Anonymous},pdfkeywords={depth-first search, parallel algorithms, directed graphs, decremental reachability},
 bookmarksopen=false,bookmarksnumbered=true}

\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{2.5ex plus .6ex minus .3ex}{1.3ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .5ex minus .3ex}{.9ex}
\titlespacing*{\paragraph}{0pt}{1.5ex plus .4ex minus .2ex}{.55em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Ot}{\widetilde{O}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\eps}{\varepsilon}
\newcommand{\whp}{w.h.p.}
\newcommand{\reach}{\leadsto}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\key}{\operatorname{key}}
\newcommand{\base}{\operatorname{base}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\appref}[1]{Appendix~\ref{#1}}
\newcounter{alg}
\newenvironment{procedure}[2]{%
  \begin{figure}[tbp]\small\refstepcounter{alg}\label{#1}%
  \hrule height .8pt\vspace{4pt}\noindent\textbf{Algorithm \thealg.}\enspace #2\par
  \vspace{3pt}\hrule height .4pt\vspace{3pt}%
}{\vspace{3pt}\hrule height .8pt\end{figure}}
\newenvironment{steps}{\begin{enumerate}[leftmargin=2.3em,label=\arabic*.,labelsep=.7em,
    topsep=2pt,itemsep=1pt,parsep=1pt]}{\end{enumerate}}
\setlist{itemsep=.3ex,topsep=.6ex,parsep=0pt}
\begin{document}
\thispagestyle{plain}

\begin{center}
  {\LARGE\bfseries Work-Efficient Parallel Depth-First Search\\[4pt]
  in Directed Graphs\par}
  \vspace{10pt}
  {\large
  \begin{tabular}{@{}c@{\hspace{3.4em}}c@{}}
    Nairen Cao & Zihui Liu\\[2pt]
    {\small\ttfamily\href{mailto:caonairen@sufe.edu.cn}{caonairen@sufe.edu.cn}} &
    {\small\ttfamily\href{mailto:240320049@fzu.edu.cn}{240320049@fzu.edu.cn}}
  \end{tabular}\par}
  \vspace{4pt}
  {\normalsize Shanghai University of Finance and Economics, Shanghai, China\par}
  \vspace{6pt}
  {\normalsize December 23, 2026\par}
\end{center}
\begin{abstract}
We give a randomized parallel algorithm for constructing a depth-first
search tree from a specified source in a directed graph. The algorithm uses $\Ot(m+n)$ work and
$\Ot(n^{6/7+\eps})$ depth with high probability on graphs with $n$
vertices and $m$ arcs. The algorithm can choose the order in which to
explore the outgoing arcs of each vertex. This gives near-linear work and sublinear depth for general directed graphs, affirmatively resolving an open question posed by Ghaffari, Grunau, and Qu (SPAA 2023).
\end{abstract}

\section{Introduction}\label{sec:intro}

A depth-first search (DFS) from a specified source visits all reachable
vertices in linear time. Its discovery and finishing orders are central
to classical graph algorithms, including Tarjan's algorithm for strongly
connected components~\citep{Tarjan}. The difficulty of parallelizing DFS
depends on the freedom to choose these orders.

When the adjacency lists have a prescribed order, even deciding which
of two vertices is discovered first is P-complete~\citep{Reif}. For many
applications, any DFS tree suffices. The standard parallel DFS problem
therefore asks for a tree that DFS can produce from the given source
for \emph{some} ordering of the adjacency lists.

Aggarwal and Anderson~\citep{AA} gave a randomized algorithm with
polylogarithmic depth and polynomial work for undirected graphs.
Aggarwal, Anderson, and Kao~\citep{AAK} extended this result to directed
graphs. A parallel algorithm is nearly work-efficient if its total
work matches the sequential time up to polylogarithmic factors. For
DFS on a graph with $n$ vertices and $m$ edges, this means $\Ot(m+n)$
work.

For undirected graphs, Goldberg, Plotkin, and Vaidya~\citep{GPV}
obtained a deterministic algorithm with $\Ot(\sqrt n)$ depth and
$\Ot((m+n)\sqrt n)$ work. Ghaffari, Grunau, and Qu~\citep{GGQ}
reduced the work to $\Ot(m+n)$ while retaining $\Ot(\sqrt n)$ depth. They posed the following
question.

\begin{center}
\begin{minipage}{.93\linewidth}
\centering\itshape
Can we compute a DFS tree of a directed graph with near-linear work and sublinear depth?
\end{minipage}
\end{center}

\subsection{Our Result}\label{sec:result}

We answer this question in the affirmative.

\begin{theorem}[Parallel directed DFS]\label{thm:main}
Let $G=(V,E)$ be a directed graph with $n$ vertices and $m$ arcs, and let
$s\in V$. For every constant $\eps>0$, there is a randomized parallel
algorithm that computes a DFS tree rooted at $s$ spanning precisely the
vertices reachable from $s$. With high probability, its work and depth are
\[
   W=\Ot_\eps(m+n)
   \qquad\text{and}\qquad
   D=O_\eps\bigl(n^{6/7+\eps}\bigr).
\]
\end{theorem}

If $s$ reaches all vertices and $n\ge2$, then $m\ge n-1$ and the
work is $\Ot_\eps(m)$. As Table~\ref{tab:prior} shows, the algorithms
for directed DFS with polylogarithmic depth allow substantially
superlinear work. \thmref{thm:main} achieves near-linear work with
larger depth. For undirected graphs, \citet{GGQ} achieve the same
work bound up to logarithmic factors with $\Ot(\sqrt n)$ depth.

\clearpage
\begin{table}[!ht]
\centering
\caption{Parallel algorithms for constructing a DFS tree when the algorithm
may choose the adjacency order. For results stated in terms of time and
processors, we use their product as an upper bound on work.}
\label{tab:prior}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllc@{}}
\toprule
Graph & Algorithm & Type & Work & Depth\\
\midrule
Undirected & Aggarwal and Anderson~\citep{AA} & Rand. & $\mathrm{poly}(n)$ & $\polylog(n)$\\
& Goldberg et al.~\citep{GPV} & Det. & $\Ot((m+n)\sqrt n)$ & $\Ot(\sqrt n)$\\
& Ghaffari et al.~\citep{GGQ} & Rand.$^{*}$ & $\Ot(m+n)$ & $\Ot(\sqrt n)$\\
\midrule
Directed & Aggarwal et al.~\citep{AAK} & Rand. & $\Ot(n\,\mathsf{MM}(n))$ & $O(\log^7 n)$\\
& Aggarwal et al.~\citep{AAK} & Det. & $\Ot(n^{7/2})$ & $\Ot(\sqrt n)$\\
& Consequence of~\citep{AAK,CGGRT} & Det. & $\mathrm{poly}(n)$ & $\polylog(n)$\\
\addlinespace[2pt]
& \textbf{This work} (\thmref{thm:main}) & Rand. & $\Ot_\eps(m+n)$ & $O_\eps(n^{6/7+\eps})$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
Rand.\ and Det.\ stand for randomized and deterministic.
$^{*}$The full version of~\citep{GGQ}, Appendix~C, also sketches a
deterministic algorithm with the same bounds up to logarithmic factors.
$\mathsf{MM}(n)$ denotes the sequential time for multiplying two $n\times n$
integer matrices in Strassen's model~\citep{AAK}.
The two bounds for~\citet{AAK} use Theorem~9 and the subsequent
paragraph of their technical report.
\end{minipage}
\end{table}

The deterministic polylogarithmic-depth bound for directed graphs in
Table~\ref{tab:prior} follows from two results. Aggarwal et al.~\citep[technical report,
Theorem~8]{AAK} reduced directed DFS to minimum-weight perfect matching
in bipartite graphs with polynomially bounded integer weights.
Chatterjee et al.~\citep{CGGRT} placed this matching problem in
deterministic NC. Their maximum-weight formulation applies by
complementing the weights, since all perfect matchings have equal size.

\subsection{Additional Related Work}\label{sec:related}

\paragraph{DFS on restricted graph classes.}
Kao and Klein~\citep{KK} solved planar directed DFS in
$O(\log^{10} n)$ time with $O(n)$ processors. For strongly connected inputs,
Kao~\citep{Kao} obtained $O(\log^5 n)$ time with
$n/\log n$ processors. Allender, Chauhan, and Datta~\citep{ACD} placed
planar directed DFS in $\mathsf{AC}^1(\mathsf{UL}\cap\mathsf{co\text{-}UL})$,
a subclass of $\mathsf{AC}^2$. Chauhan, Datta, and Praveen~\citep{CDP}
extended this result to graphs of bounded genus and gave a logspace
algorithm for graphs of bounded treewidth, in both the directed and
undirected settings.

\paragraph{Acyclic graphs and prescribed orders.}
Allender et al.~\citep{ACD} gave a logspace reduction from lexicographically
first DFS on directed acyclic graphs (DAGs) to reachability.
Naumov, Vrielink, and Garland~\citep{NVG} studied parallel DFS on DAGs
and its implementation on GPUs.

\paragraph{Directed reachability.}
A DFS tree determines all vertices reachable from its root. An
arbitrary spanning out-tree of those vertices need not be a DFS tree. For
single-source reachability,
Fineman~\citep{Fineman} obtained nearly linear work and $\Ot(n^{2/3})$
depth. Jambulapati, Liu, and Sidford~\citep{JLS} reduced the depth to
$n^{1/2+o(1)}$. Cao and Fineman~\citep{CF} obtained the same depth for
exact shortest paths with nonnegative polynomially bounded integer
weights. Ashvinkumar et al.~\citep{ABGS} obtained further depth
improvements on nonsparse digraphs.

\paragraph{Decremental reachability.}
Bernstein, Probst, and Wulff-Nilsen~\citep{BPW}
maintained strongly connected components and single-source reachability
under edge deletions in near-linear expected total time on a sequential machine against
an oblivious adversary. A parallel algorithm also needs a bound on the sum of
the update depths.
We obtain such a bound for the deletions arising in DFS.

\paragraph{Organization.}
Sections~\ref{sec:prelim} and~\ref{sec:overview} give the preliminaries
and the technique overview. Sections~\ref{sec:merge} and~\ref{sec:dfs}
reduce DFS to path queries. Sections~\ref{sec:paths} and~\ref{sec:exits}
solve these queries using the decremental algorithm of \secref{sec:dec}.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Graphs and paths.}
Write $G=(V,E)$ for the input digraph, with $n=|V|$ and $m=|E|$.
The parameters $n$ and $m$ always refer to the input graph.
For $X,Y\subseteq V(H)$, write $H[X]$ for the induced subgraph,
$H-X$ for $H[V(H)\setminus X]$, and $E_H(X,Y)$ for the arcs from
$X$ to $Y$. We write $u\reach_H v$ if $v$ is reachable from $u$
in $H$, allowing $u=v$. For $P=(v_1,\ldots,v_p)$ let
$P[i,j]=(v_i,\ldots,v_j)$, with $P[i,j]$ empty if $i>j$.
Paths and cycles are simple, and their size is the number of vertices.
We use a path or cycle in place of its vertex set when there is no
ambiguity. For a family $\calP$ of paths or cycles, $V(\calP)$ is the
union of their vertex sets.

A strongly connected component (SCC) is a maximal set of mutually
reachable vertices. We identify a component with its induced subgraph.
An SCC order is a topological order of the condensation DAG, with
arcs between distinct components directed from earlier to later.
For a graph $H$ subject to deletions, we measure the cost of inspecting
a set $X$ by its volume in the \emph{initial} graph,
\[
 \vol_H(X)=\sum_{v\in X}\bigl(1+d_H^+(v)+d_H^-(v)\bigr).
\]
We include arcs to targets in these degrees and omit the subscript
when the graph is clear.

\paragraph{Parallel computation.}
We use a randomized CRCW PRAM with $O(\log n)$-bit words. Work is the
total number of operations, and depth is the length of a longest chain
of dependent operations. The notation $\Ot$ suppresses factors
polynomial in $\log(2n)$. A subscript on $O$ or $\Ot$ indicates parameters
on which the constants and the hidden logarithmic exponents may depend.
All logarithms are to base two. An event holds \emph{with high probability}
(\whp) if its probability is at least $1-n^{-c}$ for any prescribed
constant $c>0$, upon choosing the constants in the algorithm accordingly.

The input may contain polynomially many arcs. Initially discard loops
and keep one representative per ordered pair. When identifying arcs in auxiliary graphs
we keep their multiplicities and original endpoints. We use sorting,
prefix sums, segmented reductions, list ranking, and pointer jumping on
$k$ records in $\Ot(k+1)$ work and polylogarithmic depth. We also use
ordered sets supporting batches of $k$ insertions and deletions within
these bounds. A binary trie on the identifiers suffices. Store counts
and extrema at each node and update the affected prefixes by level.
To generate independent uniform permutations, sort independent integers
drawn from a sufficiently large polynomial range. Each order is uniform
conditional on distinct keys. The probability of a tie over polynomially
many draws can be made at most $n^{-c}$.

\subsection{DFS Trees and Balanced Separators}

A DFS tree rooted at $s$ is an ordered out-tree produced by recursive
DFS starting at $s$ for some ordering of the outgoing arcs at each
vertex. It spans exactly the vertices reachable from $s$. Two vertices
of a rooted tree are \emph{incomparable} if neither is an ancestor of the
other. Earlier and later refer to preorder.

\begin{lemma}[DFS criterion]\label{lem:dfs}
An ordered spanning out-tree of the vertices reachable from $s$, rooted
at $s$ and using arcs of $G$, is a DFS tree in the given child order if
and only if no arc goes from an earlier vertex to a later incomparable
vertex.
\end{lemma}
\begin{proof}
A search must examine every arc out of a subtree before finishing that
subtree. An arc to a later incomparable vertex would discover that vertex
too soon. Conversely, at every vertex put the arcs to its children first,
in the given order. Consider the first departure of DFS from the proposed
tree. An arc to a child cannot find the child already discovered, since
all earlier discoveries followed the tree. After the last child returns,
the only possible undiscovered vertices are later incomparable vertices.
By hypothesis there is no arc to any of them.
\end{proof}

\begin{definition}[Balanced separator]\label{def:balanced}
For a digraph $H$ on $r$ vertices, a set $S$ is a balanced separator if
every SCC of $H-S$ has size at most $r/2$. A path, cycle, or family of
disjoint paths is balanced if its vertex set is a balanced separator.
We allow a single vertex as a degenerate cycle.
\end{definition}

\subsection{Static Graph Algorithms}\label{sec:static}

We use the following consequences of parallel shortest paths
\citep{CF} and the cycle separator method of~\citet{AAK}.
For subgraphs with $r$ vertices write $\Phi(r)$ for a depth bound of
$\Ot_\rho(1+r^{1/2+\rho})$ for every fixed $\rho>0$.
The hidden logarithms depend on $n$, so that the probability bounds
hold simultaneously even for small subgraphs. We give proofs in
\appref{app:static}.

\begin{lemma}[Static searches]\label{lem:static}
On a digraph with $r$ vertices and $a$ arcs, each of the following
problems can be solved in $\Ot(r+a)$ work and $\Phi(r)$ depth \whp{}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given a source set, compute distances from it and report a shortest
path to a specified reachable vertex.
\item Given targets with ordered labels, compute for each vertex the
minimum label of a reachable target, or $\infty$ if none is reachable.
\item Compute the SCCs and a topological order of the condensation.
\end{enumerate}
\end{lemma}

\begin{lemma}[Closing a path]\label{lem:close}
Let $P$ be a possibly empty directed path in $H-X$, where
$X\subseteq V(H)$. If $X\cup V(P)$ is balanced in $H$, one can find a
directed cycle $C$ in $H-X$ such that $X\cup V(C)$ is balanced in $H$,
allowing $C$ to be empty when $X$ itself is balanced. This takes
$O(\log n)$ SCC computations and at most one path search.
\end{lemma}

\begin{corollary}\label{cor:ordinary}
In a strongly connected digraph with $r$ vertices and $a$ arcs, a balanced
cycle can be found in $\Ot(r+a)$ work and $\Ot(r)$ depth \whp{}
\end{corollary}

\section{Technique Overview}\label{sec:overview}

A directed cycle is useful for DFS because a search can visit all of
its vertices consecutively, regardless of the vertex at which it enters.
A directed path has a weaker property. The search can visit the suffix
starting at its entry vertex, but the prefix may remain undiscovered.
This difference accounts for two separate steps in our algorithm.
We first construct a family of disjoint paths whose removal leaves
small SCCs. We then use searches between these paths to construct disjoint
cycles. A final search visits the cycles and determines where to attach
the remaining subtrees.

The cost of the searches depends on three parameters. We use $B$ to
bound SCC sizes outside the paths, $L$ to control the number of searches
between paths, and $M$ to bound the size of an SCC in which a cycle is
recomputed during a search. Throughout, $1\le L\le B\le n$ and
$1\le M\le B$. We derive their values at the end of this section.

\subsection{Separating Large Strongly Connected Components}

First restrict $G$ to the vertices reachable from $s$ by a static search.
If the SCCs are small, a variant of the cycle separator algorithm of
\citet{AAK} suffices. Choose an SCC by estimating how many vertices
are reachable from each component. Begin the DFS with a path from the
root to a balanced cycle of the chosen SCC and continue around the cycle.
When backtracking along this path, the first outgoing arc that can reach
a remaining vertex determines the subtree containing that vertex. The
subtrees can then be constructed independently. The choice of SCC
ensures that if a subtree is still large, the next selected SCC is at
most half as large as its predecessor. \appref{app:small} proves the
following bound.

\begin{lemma}[DFS with small SCCs]\label{lem:small}
Let $H$ have $r$ vertices and $a$ arcs, with all vertices reachable
from its root. If every SCC has at most $2B$ vertices, a DFS tree of $H$
can be found in $\Ot(r+a)$ work and $\Ot(B)+\Phi(r)$ depth \whp{}
\end{lemma}

The difficulty is to handle an SCC much larger than $B$. Constructing
a balanced cycle by Corollary~\ref{cor:ordinary} could take linear depth.
We first obtain a separator consisting of several paths.

\begin{lemma}[Disjoint paths]\label{lem:paths}
In a strongly connected digraph $H$ on $r>B$ vertices with $a$ arcs,
one can find $\Ot(r/B)$ vertex-disjoint directed paths whose removal
leaves only SCCs of size at most $B$. This takes $\Ot(r+a)$ work and
$\Ot(B)+\Phi(r)$ depth \whp{}
\end{lemma}

The proof in \secref{sec:merge} combines the directed path reduction
of~\citet{AAK} with the parallel merging procedure of~\citet{GGQ}.
Starting with singleton paths, we search from the ends of some paths
toward the first halves of others. A join keeps a prefix of the first
path and a suffix of the second. The remaining pieces cannot all be
discarded, since they may form a large SCC together with vertices
outside the paths.

The parallel search identifies two sets, the suffixes removed from
the starting paths and the first halves of the target paths that
received no join. No vertex of the first set can reach the second
through unused vertices outside the paths. If adding either set alone
to those unused vertices created an SCC with more than half the
vertices, the two large SCCs would intersect and give such a path.
We can therefore discard one of the sets while preserving balance.
Ending each search phase when fewer than $\ceil{r/B}$ stacks remain
active bounds its depth.

\subsection{From Paths to Cycles and a DFS Tree}

Let $\calP$ be the paths given by \lemref{lem:paths} in an SCC $H$ on
$r>2B$ vertices, and put $F=H-V(\calP)$. An important feature of the
construction is that no vertex of $\calP$ is ever added back to $F$.
Every SCC of $F$ therefore continues to have at most $B$ vertices.
To move between paths we use the following operations.

\begin{definition}[Path queries]\label{def:query}
The input consists of a digraph $F$, a set $T$ of additional sink vertices
called targets, and arcs from $F$ to $T$. Initially all targets are active.
A present vertex $v$ of $F$ is \emph{live} if it can reach an active target.
The data structure reports the initial live vertices and each subsequent
change, with deleted vertices treated as nonlive. There are two operations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given a live vertex $x$, return a simple path from $x$ to an active
target and delete all its vertices in $F$. The target remains active.
\item Deactivate a specified set of active targets.
\end{enumerate}
Operations may depend on the input, previous paths, and exact liveness
bits. Unreported choices, internal data, and operation times are private.
\end{definition}

\paragraph{Constructing a balanced separator.}
Maintain a stack forming a directed path. The unused vertices of each
path in $\calP$ form a prefix. If the prefix has $h$ vertices, reserve
its last $\min\{h,L\}$ vertices in a set $X$ and make the other vertices
active targets. Pop back to the deepest stack vertex that can reach an
active target through unused vertices of $F$, and extend the stack to
that target. If there is no such vertex, empty the stack and start at
any active target. Upon entering an unused prefix,
append the entire suffix beginning at the entry. This uses at least $L+1$
vertices of $\calP$. Thus there are at most $r/(L+1)$ extensions, and
$|X|\le L|\calP|$ throughout.

Why does restricting the possible entries preserve balance? Separate the
vertices off the stack and outside $X$ into those still available for an
extension and those already popped or unable to reach a target. There
is no arc from the second set to the first. Consider the step at which
the second set first contains at least half the graph. For a pop, take
the stack just before the step. For an extension, take it just after
the step. In the latter case many vertices may lose reachability at
once, but all of them lie in $F$, so each of their SCCs has size at
most $B$. In either case the selected stack together with $X$ separates
$H$. \lemref{lem:cross} gives the full argument, including the boundary
cases.

Close the stack to a cycle by \lemref{lem:close} and treat each vertex
of $X$ as a singleton cycle. Recurse in parallel on SCCs of size greater
than $2B$. Balance bounds the recursion depth by $O(\log n)$. Summing
$1+L|\calP|$ over the calls gives $\Ot(n(1+L)/B)$ disjoint cycles.

\paragraph{Constructing the tree.}
Now use the vertices of undiscovered cycles as targets and the vertices
outside the cycles as the search graph. Start at $s$. Each extension
of the stack visits a new cycle in its entirety. The discovery arcs
form a partial DFS tree that contains every cycle vertex. When a vertex
is popped, its unexplored arcs can lead only to subtrees that contain
no new cycle. Ordering the arcs to the remaining graph by the pop times
of their tails assigns each remaining vertex to a unique subtree.
All these subtrees have SCCs of size at most $2B$, so \lemref{lem:small}
applies to them in parallel. The following lemma, proved in
\secref{sec:dfs}, combines the two uses of path queries.

\begin{lemma}[Reduction to path queries]\label{lem:reduction}
At each of $O(\log n)$ depths of the separator recursion, and once more
when constructing the tree, the algorithm uses a collection of instances
of Definition~\ref{def:query} with $O(n)$ vertices and $O(m+n)$ arcs in
total. Every initial SCC of a search graph has size at most $2B$.
The maximum number $q$ of path queries and target deactivation batches
in any one collection satisfies
\begin{equation}\label{eq:q}
   q=\Ot\left(\frac{n}{L}+\frac{n(1+L)}{B}\right).
\end{equation}
Outside these operations, the total work is $\Ot(m+n)$ and the depth
is $\Ot(B+1+q)+\Phi(n)$ \whp{}
\end{lemma}

\subsection{Finding Paths to a Decreasing Set of Targets}

Searching all of $F$ from scratch for every query can cost
$\Omega(q|E(F)|)$ work. We maintain the reachability bits under deletions and
compute paths only in subgraphs along the route to a target. Two
properties are needed. The number of consecutive updates must be small,
and the total size of the subgraphs inspected must be nearly linear.

\paragraph{Fixed separator cycles.}
In each SCC of $F$ of size greater than $M$, compute a balanced cycle
and recurse on the SCCs left after its removal. At each level, group
consecutive small SCCs in topological order into leaves. This gives a
decomposition of logarithmic height with $K=\Ot(n/M)$ separator cycles.
The cycles remain available to the search. Between visits to separator
cycles a path follows the topological order of the remaining components.

\paragraph{Reachability through a cycle.}
At a node of the decomposition with separator cycle $C$, a path can
either avoid $C$ or reach $C$ and leave it at a suitable vertex.
All vertices of $C$ have the same reachable targets. This allows us
to maintain reachability to $C$ separately from reachability to the
targets after deleting $C$. We prefer a path avoiding $C$ whenever
one exists. Otherwise every vertex on the approach to $C$ must use
$C$ to reach a target, whereas every vertex after the last departure
can avoid $C$. The two parts are therefore disjoint.

We implement these tests in auxiliary graphs, one for the targets and
one for each separator cycle. Outside copies of the leaves their arcs
go forward in a fixed order. Each vertex and arc has only
polylogarithmically many copies because it occurs only along an
ancestor chain. Successor pointers in a forest specify the route up
to the first separator cycle or target. Reporting this route lets us
compute its paths inside different components in parallel.

\paragraph{Deleting a separator cycle.}
When the path first meets a separator cycle, remove the preceding segment and
the whole cycle from the maintained graph. Starting at the entry, follow
the cycle to the \emph{last} vertex with an arc to an active target or to
a vertex that can still reach one. No skipped vertex of the cycle can
reach a target once the used prefix has been removed. Indeed, the last
contact of such a path with the skipped suffix would give a later
departure. Hence this deletion preserves every subsequent answer, and
each separator cycle is encountered at most once. There are
$O(1+q+K)$ batches of reachability updates. \secref{sec:paths} proves
these claims and gives the representation of the successor pointers.

\paragraph{Choosing an outgoing arc.}
Every SCC inside a leaf has size at most $M$, but deleting a single
vertex may require a search of that entire SCC.
To bound this work, fix a set $S$ that formed an SCC when it was
created. As long as a live SCC $H$ containing more than half of $S$
survives, select an outgoing arc of the \emph{original set} $S$.
An arc is eligible if $H$ can still reach its tail inside the surviving
part of $S$ and its head permits a continuation. The eligible set can
only shrink. When $H$ splits, the live child larger than $|S|/2$,
if any, inherits $S$. Every other live child starts with a set at most
half as large.

Choose uniformly among eligible arcs. On the first visit to a leaf
in a query, start at the entry in $H$ and form a
path $Q$ to and around a balanced cycle of $H$, independently of this
choice. Order the eligible arcs by the last position of $Q$ from which
their tails can be reached without meeting $Q$ again. Use $Q$ up to
this position for the selected arc. Any surviving SCC inside $S$ of size
greater than $|S|/2$ must still meet $Q$, by balance. Consequently every
remaining eligible arc has a strictly later position. With conditional
probability at least $1/2$, at least half the eligible arcs disappear.
Thus each set is used on only $O(\log n)$ first visits with high
probability.
\secref{sec:exits} proves the conditional bound for adaptively chosen
queries and accounts for all copies of a vertex.

\paragraph{When to recompute a cycle.}
The local cycles defining $Q$ need to be current only on the first
visit to a leaf in a query. A return to the same leaf requires the path
to pass through a separator cycle of an ancestor, which is then deleted.
Thus a fixed leaf has only $O(\log n)$ such returns over all queries.
We handle returns with static searches and recompute affected local
cycles in parallel at the end of each query. Recomputing after every
separator cycle could cost $\Ot(KM)$ depth. Recomputing once per query
costs only $\Ot(qM)$.

\subsection{Maintaining Reachability Under Deletions}

Each vertex in a leaf belongs to logarithmically many nested sets $S$
in each copy of that leaf. Every deletion inside its SCC is caused by a path
computed in one such set, which contains the entire SCC before the
deletion. Thus only polylogarithmically many batches affect the
interior of the SCC containing a given vertex. For a batch of
deletions, count an SCC of the graph immediately before the batch if
the batch deletes a vertex of that SCC or an arc with both endpoints
in it. A deletion between SCCs or a change of target status alone
does not count.

\begin{lemma}[Decremental reachability]\label{lem:dec}
Let $H$ be a digraph on $n$ vertices and $m$ arcs with a set of targets.
Under $b\le n$ batches of
arc deletions, vertex deletions, and target removals, suppose that for
each vertex its SCC is counted in at most $\tau=\polylog n$ batches.
There is a randomized algorithm that maintains the SCC partition and
reports the initial bits of reachability to the target set and all
subsequent changes. For each fixed $\eta>0$, the total work and depth,
including initialization, are
\[
                \Ot_\eta(m+n)
         \qquad\text{and}\qquad
                O_\eta\bigl(n^{1/2+\eta}\sqrt{b+1}\bigr)
\]
\whp{} The same bounds apply to a collection of instances created and
updated during the $b$ batches if the total number of vertices at
creation is $\Ot(n)$ and their total initial volume is $\Ot(m+n)$,
summed over all instances ever created. In each
instance the bound on counted batches is per vertex. The sequence of
updates may depend on previous exact answers and must be independent
of the algorithm's private random ranks.
\end{lemma}

To see why the per-vertex condition is useful, first consider a DAG.
Even if no component splits, deleting a single arc can invalidate a
long chain of paths to a target. We partition a topological order into
consecutive blocks and recursively subdivide them, with branching
factor $\ceil{n^\delta}$ for a small constant $\delta>0$. A path that
leaves a block cannot return. In a block, the exits are arcs to other blocks and
arcs from targets to a common sink. A vertex stores the minimum
key of an exit reachable within its block. At the root all active exits have key zero,
so a finite label means a target is reachable. Each child breaks ties between
exits with the same parent value
using a private random permutation. A child label appends the rank
of its minimizing exit to the parent value. Dropping this last rank
recovers the parent label.

While a parent label is fixed, the set of reachable exits
attaining it can only shrink. The number of changes of the minimum rank is therefore
bounded by the number of record minima in a random permutation.
At constant height this gives polylogarithmically many changes per
vertex. When only exit keys increase, precisely those vertices
whose minimizing exits received larger keys require new labels. For a general
digraph we partition in SCC
order, process internal deletions in parallel, and correct the exits in
reverse order. We subdivide a large SCC when it splits. The hypothesis
of \lemref{lem:dec} bounds the total size of the SCCs inspected for
internal deletions.

The depth estimate uses the sizes of the searches actually performed.
If $z_i$ is the largest search size in round $i$, then
$\sum_i z_i=\Ot(n)$. There are $R=\Ot((b+1)n^\delta)$ rounds.
Cauchy--Schwarz gives
\[
       \sum_{i=1}^R\sqrt{z_i}
          \le \sqrt{R\sum_{i=1}^R z_i}
          =\Ot\bigl(n^{(1+\delta)/2}\sqrt{b+1}\bigr).
\]
Choosing $\delta$ and the exponent in the static search bound
sufficiently small yields \lemref{lem:dec}. The proof in \secref{sec:dec}
also accounts for updates that require no search.

\subsection{Work and Depth of the DFS Algorithm}\label{sec:parameters}

Computing the initial SCC order takes $\Phi(n)$ depth. Within the
SCCs, initializing all cycles takes $\Ot(B)$ depth. The searches in
leaves and the reachability updates have the same aggregate bound
for $b=O(1+q+K)$ batches, which also covers $\Phi(n)$. Recomputing
local cycles adds $\Ot(qM)$ depth. Sections~\ref{sec:paths}
and~\ref{sec:exits} prove the following bound.

\begin{lemma}[Path queries]\label{lem:queries}
Consider instances of Definition~\ref{def:query} with $O(n)$ vertices
and $O(m+n)$ arcs in total, in which every initial SCC of $F$ has size
at most $2B$. Let $q$ count all path queries and batches of target
deactivations. Suppose $q+n/M=O(n^{1-\gamma})$ for some constant
$\gamma>0$. For each fixed $\eta>0$, the operations, including
initialization, take
\begin{equation}\label{eq:query}
 W=\Ot_\eta(m+n),\qquad
 D=\Ot(B+qM)+O_\eta\left(n^{1/2+\eta}\sqrt{1+q+n/M}\right)
\end{equation}
with high probability. The instances may be processed concurrently.
\end{lemma}

\begin{proof}[Proof of \thmref{thm:main}]
In~\eqref{eq:q}, the terms $n/L$ and $nL/B$ are equal for
$L=\sqrt B$, up to rounding. This gives $q=\Ot(n/\sqrt B)$.
For $M\le\sqrt B$, the three contributions to depth
in~\eqref{eq:query}, omitting logarithmic factors and $n^\eta$, are
\[
                 B,\qquad \frac{nM}{\sqrt B},\qquad \frac{n}{\sqrt M}.
\]
Equating the last two gives $B=M^3$. Equating the first and last
then gives $M^{7/2}=n$. We take
\begin{equation}\label{eq:params}
  B=\ceil{n^{6/7}},\qquad L=\ceil{n^{3/7}},\qquad M=\ceil{n^{2/7}}.
\end{equation}
Since $q=\Ot(n^{4/7})$ and $q+n/M=\Ot(n^{5/7})$, the hypothesis
of \lemref{lem:queries} holds for every collection in
\lemref{lem:reduction}.
Table~\ref{tab:depth} lists the resulting bounds.
The total work over the $O(\log n)$ collections is $\Ot_\eta(m+n)$.
Both $B+qM$ and $\sqrt{n(1+q+n/M)}$ are $\Ot(n^{6/7})$.
The remaining depth $\Ot(B+1+q)+\Phi(n)$ of \lemref{lem:reduction}
is also within the claimed bound. Take $0<\eta<\eps$ to absorb all
logarithmic factors, including the number of collections. A union bound gives
the high-probability guarantee.
\end{proof}

\begin{table}[!ht]
\centering
\caption{Counts and depth bounds for one collection of path queries.
The last column uses~\eqref{eq:params}. We omit polylogarithmic
factors and the factor $n^\eta$ in~\eqref{eq:query}.}
\label{tab:depth}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Quantity & Bound & After substitution\\
\midrule
Paths from \lemref{lem:paths}, summed over the calls & $n/B$ & $n^{1/7}$\\
Path queries and deactivation batches, $q$ & $n/L+n(1+L)/B$ & $n^{4/7}$\\
Fixed separator cycles, $K$ & $n/M$ & $n^{5/7}$\\
\midrule
Depth of initializing cycles & $B$ & $n^{6/7}$\\
Depth of recomputing cycles & $qM$ & $n^{6/7}$\\
Depth of updates and path searches & $\sqrt{n(1+q+K)}$ & $n^{6/7}$\\
\bottomrule
\end{tabular*}
\end{table}

\section{Separators Consisting of Disjoint Paths}\label{sec:merge}

We prove \lemref{lem:paths} by repeatedly halving the number of paths
in a balanced family. We first give a sufficient condition for keeping
the family balanced, then implement it by parallel searches, and finally
bound the number of phases. The construction uses the directed path
reduction of~\citet{AAK} and the parallel stacks of~\citet[Section~4]{GGQ}.

\subsection{Joining Directed Paths}

Work in a strongly connected graph $H$ with $N$ vertices. Let $\calP$ be
a balanced family of disjoint paths. In one phase, partition $\calP$ into
active paths, target paths, and inactive paths. For a target path
$P=(v_1,\ldots,v_p)$ we allow entry at the vertices
$v_1,\ldots,v_{\ceil{p/2}}$. From an active path
$Q=(u_1,\ldots,u_h)$ we may leave at any vertex. A path from $u_i$ to
$v_j$ with interior outside $V(\calP)$ lets us concatenate
$Q[1,i]$, this path, and $P[j,p]$, using shared endpoints just once.
The prefix $P[1,j-1]$ has size at most $\floor{p/2}$ and becomes a target
path. We omit empty paths throughout.

The joins must use distinct active paths, distinct target paths, and
pairwise disjoint interiors. An active path that does not participate
in a join can be discarded in full or left unfinished. In the latter
case we keep a nonempty prefix, possibly extended by a simple path
outside $V(\calP)$. All retained paths and extensions must
be disjoint. Let
\begin{itemize}
\item $A$ consist of the parts of the original active paths that were
removed from their ends, including a whole path if nothing was retained,
\item $Y$ consist of the allowed entries on target paths that were not
joined, and
\item $F$ consist of the vertices outside $V(\calP)$ used by neither the
joins nor the retained extensions.
\end{itemize}
The condition on the three sets is
\begin{equation}\label{eq:nopath}
 \text{No directed path from $A$ to $Y$ has all its internal vertices in $F$.}
\end{equation}
Maximality of the joins alone does not imply~\eqref{eq:nopath}.
With one active path $(u_1,u_2)$ and two singleton targets $v_1,v_2$,
joining $u_1$ to $v_1$ is maximal even if the arc $(u_2,v_2)$ violates
the condition.

\begin{lemma}\label{lem:release}
Under~\eqref{eq:nopath}, at least one of $H[F\cup A]$ and $H[F\cup Y]$
has all SCCs of size at most $N/2$.
\end{lemma}
\begin{proof}
Otherwise choose an SCC of size greater than $N/2$ in each graph.
They intersect in $F$. The first meets $A$ and the second meets $Y$
because balance bounds the size of every SCC of $H[F]$ by $N/2$.
A path in the first SCC from $A$ to the intersection followed by one
in the second SCC to $Y$ gives a walk. Trim it to the last vertex of
$A$ and the first subsequent vertex of $Y$, and remove cycles.
The resulting path contradicts~\eqref{eq:nopath}.
\end{proof}

\subsection{Computing the Joins in Parallel}

\begin{lemma}\label{lem:stacks}
For an integer $\beta\ge1$, we can satisfy~\eqref{eq:nopath} with fewer than
$\beta$ unfinished paths, in $\Ot(N+|E(H)|)$ work and $\Ot(1+N/\beta)$ depth
\whp{}
\end{lemma}
\begin{proof}
Start a stack with the vertices of each active path in order. Make
vertices outside $V(\calP)$ available and replace each target path by one
available sink. For each tail and sink retain one arc to an allowed entry, storing
the identity of that entry. No vertex of $\calP$ is available for
internal use.

While at least $\beta$ stacks are running, compute a maximal bipartite matching
from their top vertices to the available out-neighbors. A matched stack
pushes the matched vertex, which becomes unavailable permanently. A stack
matched to a sink finishes with a join. Each unmatched stack pops its
top vertex, which we mark as dead. An empty stack stops. At termination
keep every vertex of each unfinished stack, including the top of its
extension. The original vertices on that stack form a nonempty prefix,
since the stack would have stopped upon becoming empty.

When a vertex dies, none of its out-neighbors is available after that
round, by maximality. Availability only decreases. Suppose a path as in
\eqref{eq:nopath} existed. Its initial vertex is dead. After the last dead
vertex on the path, the next vertex is either a vertex of $F$ that never
died or an allowed entry of an unused target. In the former case the
vertex was never pushed, since pushed vertices that survive belong to
retained paths. In both cases the corresponding vertex or sink is still
available. This is a contradiction.

Every vertex is pushed at most once and popped at most once. Each round
performs at least $\beta$ operations. To bound the work of matching, maintain
for each top vertex an ordered set of available out-neighbors, deleting
each newly unavailable vertex from all incoming lists in parallel.
In subround $i=0,1,\ldots$, each remaining top vertex proposes up to
$2^i$ available neighbors. Compute a maximal matching on the proposals.
A top vertex that is still unmatched loses all its proposed neighbors.
Stop considering it when there are no choices left. There are logarithmically
many subrounds. For a fixed top vertex, charge every proposal before
its last subround to a distinct lost incidence. Its last subround has
at most twice as many proposals as the preceding one, since the
preceding budget was exhausted. A single proposal in the first subround
can be charged to the push or pop in this round. Lost incidences remain
unavailable even if the same vertex later returns to the top.

To compute the matching in a subround, order the proposal edges uniformly
at random and select all edges first at both endpoints. Remove their endpoints
and repeat with a fresh order. For an edge $uv$ the probability of
selection is $1/(d(u)+d(v)-1)$, where degrees count remaining proposals. Thus
the expected sum of $d(u)+d(v)$ over selected edges
is at least the current edge count. Each removed edge contributes at
most twice to this sum. The expected number of remaining edges decreases by a factor of at
least two. After $O(\log n)$ iterations no edges remain \whp{} Sorting
implements the orders and matching steps. Compacting the lists of running
stacks and proposals gives the stated work and depth.
\end{proof}

\subsection{Reducing the Number of Paths}

\begin{lemma}\label{lem:reduce}
Fix an integer $\beta\ge1$ and let $J=1+\ceil{\log(n+1)}$. From a balanced
family of $k\ge64\beta J$ paths
one can construct a balanced family of at most $k/2$ paths in
$\Ot(N+|E(H)|)$ work and $\Ot(1+N/\beta)+\Phi(N)$ depth \whp{}
\end{lemma}
\begin{proof}
Set $a=\floor{k/(4J)}\ge4\beta$. Start with $a$ active paths and all other
paths as targets. In each phase apply \lemref{lem:stacks}. Keep the
successful concatenations and unfinished stacks active. A joined target
has already been replaced by its shortened prefix. Treat the other
pieces as follows.

\paragraph{Case 1. Every SCC of $H[F\cup Y]$ has size at most $N/2$.}
Discard the allowed prefix of every unused target and keep its remaining
suffix as a target. Keep each nonempty path or suffix in $A$ as an inactive
path. The new complement is $F\cup Y$. Every target has at most half its
previous size, and at most $a$ inactive paths were added.

\paragraph{Case 2. Some SCC of $H[F\cup Y]$ has size greater than $N/2$.}
Discard $A$ and retain the unused targets unchanged. The new complement
is $F\cup A$, which satisfies the bound by \lemref{lem:release}.
If there were $u$ successful joins, then $u$ targets were at least halved.
If $u<a/2$, more than $a/2-\beta\ge a/4$ stacks became empty.

\smallskip
In either case replenish the active paths from the remaining targets up
to $a$, or until no targets remain. Inactive paths stay inactive.
The process stops when no targets remain. There are at most $J$ halvings
per original target, and a target taken to replenish the active set
never becomes a target again. Hence Case~1 occurs at most $J$ times.
Every nonfinal occurrence of Case~2 either halves at least $a/2$ targets
or permanently removes at least $a/4$ targets from consideration.
This gives $O(kJ/a)=O(J^2)$ phases in total. There are at most
$a+Ja\le k/2$ paths at the end. The SCC test in each phase is supplied
by \lemref{lem:static}.
\end{proof}

\begin{proof}[Proof of \lemref{lem:paths}]
For each current SCC on $N>B$ vertices set $\beta=\ceil{N/B}$ and start with
singleton paths. Repeatedly apply \lemref{lem:reduce} until the family
has fewer than $64\beta J$ paths. Retain that family. Recursively process each
SCC of the complement of size greater than $B$. Each recursive SCC has at
most half the vertices of its parent. At a fixed depth the SCCs are disjoint. Since
$\ceil{N/B}\le 2N/B$ whenever $N>B$, they contribute $O(Jr/B)$ paths
in total. This gives the
claimed number of paths. At each depth all calls run concurrently and
their incident volumes sum to $O(r+a)$. Each use of
\lemref{lem:reduce} has $N/\beta\le B$. The logarithmic numbers of reductions
and recursion depths are absorbed by the stated bounds.
\end{proof}

\section{From Disjoint Paths to a DFS Tree}\label{sec:dfs}

The proof of \lemref{lem:reduction} uses two searches. The first
selects a separator in each large SCC. The second starts at $s$ and
constructs a partial DFS tree. Only discovery arcs of the second search
are retained in the output.

\subsection{A Balanced Separator from a DFS Stack}\label{sec:temp}

Let $H$ be an SCC on $r>2B$ vertices. Apply \lemref{lem:paths} to obtain
$k=\Ot(r/B)$ paths $\calP$, and set $F=H-V(\calP)$. Every SCC of $F$ has
size at most $B$. The graph used in Definition~\ref{def:query} consists
of $F$ with the vertices of $\calP$ as additional sinks. For these sinks,
keep just the incoming arcs from $F$. The original arcs of $H$ are still
available for deciding how to extend the DFS stack.

The unused vertices of each path in $\calP$ always form a prefix,
initially the entire path. In a prefix of size $h$ make only the first $(h-L)_+$
vertices active targets, where $(z)_+=\max\{z,0\}$. Put the remaining
$\min\{h,L\}$ vertices of the prefix in a set $X$. If we enter a path at
an active vertex, append the entire suffix from that vertex through the
end of the unused prefix. Shorten the prefix, and deactivate both the
targets just used and the targets now in $X$. No target is reactivated.
We may omit the vertices initially in $X$ from the target set and
store them separately. Figure~\ref{fig:prefix} shows an update.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.82cm,y=.67cm,>=Stealth,font=\small]
 \definecolor{used}{RGB}{211,229,241}
 \definecolor{hold}{RGB}{232,232,232}
 \foreach \y/\a/\b/\txt in {2/9/12/Before,0/2/5/After}{
   \node[anchor=east] at (-.17,\y+.5) {\txt};
   \fill[hold] (\a,\y) rectangle (\b,\y+1);
   \fill[used] (\b,\y) rectangle (12,\y+1);
   \draw[black!75] (0,\y) rectangle (12,\y+1);
   \foreach \i in {1,...,11}{\draw[black!55] (\i,\y)--(\i,\y+1);}
   \foreach \i in {1,...,12}{\node at (\i-.5,\y+.5) {$v_{\i}$};}
 }
 \node[anchor=south] at (5.5,3.55) {entry};
 \draw[->,thick] (5.5,3.60)--(5.5,3.02);
 \foreach \a/\b/\t in {0/2/active,2/5/in $X$,5/12/appended to the stack}{
 \draw[decorate,decoration={brace,amplitude=3.8pt,mirror}] (\a+.05,-.11)--(\b-.05,-.11)
 node[midway,below=5pt]{\t};}
 \draw[->,semithick] (5.5,1.88)--(5.5,1.12);
\end{tikzpicture}
\caption{Updating one path for $L=3$. Entering at $v_6$ uses seven
vertices. Of the five vertices that remain, $v_3,v_4,v_5$ become
inactive. Vertices on this path never enter the graph $F$.}
\label{fig:prefix}
\end{figure}

Let $S$ denote the current stack, in path order. At the boundaries between
stack operations use the partition
\begin{equation}\label{eq:partition}
       V(H)=\mathcal D\mathbin{\dot\cup} S\mathbin{\dot\cup}
                     X\mathbin{\dot\cup} \mathcal W .
\end{equation}
In this partition $\mathcal W$ consists of the active targets and live unused
vertices of $F$, and $\mathcal D$ consists of popped vertices and nonlive unused
vertices of $F$. Initially $S$ is empty. Popped vertices are never used again.

\begin{procedure}{alg:temp}{Temporary search in a strongly connected subgraph $H$}
\noindent\textbf{Input.} The paths $\calP$, the threshold $L$, and the graph $F=H-V(\calP)$.
\begin{steps}
\item Initialize the targets, $S,X,\mathcal D,\mathcal W$, and the path queries on $F$.
\item While there is an active target, perform the following steps.
  \begin{enumerate}[label=(\alph*),leftmargin=1.9em]
  \item Find the deepest stack vertex with an arc into $\mathcal W$. Pop the strict
  suffix after it, or the whole stack if no such vertex exists.
  \item If the stack is empty, start at any active target. Otherwise take
  an arc from the top into $\mathcal W$. If its head lies in $F$, append the path
  returned by a query from that head, stopping at the target.
  \item Continue along the chosen target's path to the end of its unused
  prefix. Count the target once. Update active targets and the partition.
  \end{enumerate}
\item Pop the remaining stack. Ignore empty pops. Regard steps 2(b)--2(c)
together as one extension.
\end{steps}
\noindent The separator is read at the boundary specified in \lemref{lem:cross}.
\end{procedure}

Algorithm~\ref{alg:temp} describes the search. Each extension uses at least
$L+1$ new vertices of $\calP$. There are at most $r/(L+1)$ extensions and
at most one more pop operation than extensions. The set $\mathcal W$ decreases and
$\mathcal D$ increases. Moreover,
\begin{equation}\label{eq:cut}
                     E_H(\mathcal D,\mathcal W)=\varnothing .
\end{equation}
For a nonlive vertex in $F$, this follows from the definition of liveness.
At a pop, every popped vertex has no arc into $\mathcal W$, and thereafter $\mathcal W$
only loses vertices.

\begin{lemma}\label{lem:cross}
At some operation boundary $S\cup X$ is a balanced separator of $H$.
It suffices to examine the first operation at which $|\mathcal D|$ reaches $r/2$,
as well as the initial and final states.
\end{lemma}
\begin{proof}
If $|\mathcal D|\ge r/2$ initially, then $\mathcal D\subseteq V(F)$ and
$|\mathcal W|\le r/2$.
Use~\eqref{eq:cut} and the SCC bound on $F$. Otherwise consider the first
operation with $|\mathcal D_-|<r/2\le |\mathcal D_+|$, where subscripts $-$ and $+$ refer
to the states immediately before and after the operation.

If a suffix $Y$ was popped, use the state \emph{before} the pop. Indeed,
$|\mathcal W_-|\le r-|\mathcal D_-|-|Y|\le r/2$, and an SCC of $H-(S_-\cup X_-)$ cannot
meet both $\mathcal D_-$ and $\mathcal W_-$ by~\eqref{eq:cut}.

If the operation was an extension, including one starting with an empty
stack, use the state \emph{after} the extension. Let $J=\mathcal D_+\setminus \mathcal D_-$.
No vertex was popped. Each target deactivated during the extension belongs
to $S_+$ or $X_+$. Thus $J\subseteq V(F)\cap \mathcal W_-$. In the order
$\mathcal D_-,J,\mathcal W_+$ there are no forward arcs between the three sets, by applying
\eqref{eq:cut} on both sides of the operation. The first and last sets
have size at most $r/2$, and every SCC of $H[J]$ has size at most $B$.
This proves balance even if $J$ itself is large.

If there is no crossing, $\mathcal W$ and $S$ are empty at termination and
$|\mathcal D|<r/2$. In this case $X$ suffices.
\end{proof}

\paragraph{Implementation.}
Store the stack in order with an index for each position. On appending
a vertex, scan its outgoing arcs to form a set of its current neighbors
in $\mathcal W$. A vertex leaving $\mathcal W$ sends deletion notices along its incoming
arcs. A maximum over positions with nonempty sets gives the next
departure. Maintain the sizes in~\eqref{eq:partition} by batch counts.
A pop is known in advance. At an extension we need the new state only.
Consequently we may stop at the first crossing and read out the selected
stack and $X$ just once. Each vertex is appended at most once and leaves
$\mathcal W$ at most once. All stack and target changes outside the path queries
therefore take $\Ot(r+|E(H)|)$ work and $\Ot(1+r/L)$ depth.

\subsection{A Family of Disjoint Cycles}\label{sec:cycles}

Apply \lemref{lem:close} to the selected $S,X$. Use the resulting cycle
if nonempty and include each vertex of $X$ as its own one-vertex cycle.
The cycles are disjoint. Their number is at most $1+kL$, and every SCC
after removing them has size at most $r/2$.

Start with the SCCs of the input of size greater than $2B$. At each
recursive call perform the preceding construction, then recurse in
parallel on the remaining SCCs of size greater than $2B$. Use fresh
paths and fresh instances of the path algorithm. At a fixed depth the
subgraphs are disjoint. Their sizes sum to at most $n$, so there are
at most $n/(2B)$ calls and $\Ot(n/B)$ paths at that depth. The number
of path queries and deactivation batches is $O(n/L)$ per depth. After
$O(\log n)$ depths we have a family $\calC$ of disjoint directed cycles
with
\begin{equation}\label{eq:g}
     g=|\calC|=\Ot\bigl((n/B)(1+L)\bigr)
     \quad\text{and}\quad
     \max_{U\text{ an SCC of }G-V(\calC)}|U|\le 2B ,
\end{equation}
where the maximum of an empty collection is zero.

\subsection{Constructing the Partial DFS Tree}\label{sec:partial}

We next build a tree containing $V(\calC)$. A vertex remains
discovered after it is popped. Whenever we first reach a cycle in $\calC$,
traverse it in directed order starting
at the entry vertex and omit the arc that closes it. Thus at an operation
boundary each cycle is either wholly discovered or wholly undiscovered.

Discover $s$ and traverse its cycle if it belongs to one. Start the stack
with this path. Initialize a new instance of Definition~\ref{def:query}
on the remaining vertices outside the cycles, taking the vertices of
undiscovered cycles as targets. In particular, $s$ is excluded even if it
lies on no cycle. The SCC size bound follows from~\eqref{eq:g}.

As long as an undiscovered cycle remains, find the deepest stack vertex
with an arc to an active target or a live unused vertex. Pop the strict
suffix after it. Follow such an arc, use a path query if needed, and
traverse the cycle just reached. Append the new vertices and deactivate
all targets on the cycle. Record the discovery arcs, ordering the children
of a vertex by the time of attachment. When the last cycle has been
discovered, pop the remaining stack. Within a simultaneous pop, order
the popped vertices from deepest to shallowest.

\begin{lemma}[Pop property]\label{lem:pop}
The search can continue until all cycles have been visited. When $u$
is popped, let $A_u$ be the
set of vertices then undiscovered. There is no path from $u$ to a vertex
discovered in a later extension with all vertices after $u$ in $A_u$.
\end{lemma}
\begin{proof}
At a pop there is no path from the popped vertex through unused vertices
to an undiscovered cycle. Otherwise the arc starting that path would
lead to an active target or a live vertex, taking the first cycle met.
As the unused set and the set of undiscovered cycles decrease, this
exclusion persists.

If a cycle remains, take a path from $s$ to it and consider the last
discovered vertex on the path. It has a continuation through unused
vertices to an undiscovered cycle. It cannot have been popped and hence
lies on the stack. This proves progress. Finally a vertex discovered
in a later extension either belongs to a cycle that was undiscovered at
the pop, or has a continuation along the extension to such a cycle.
All vertices of that continuation were in $A_u$. Concatenating the
alleged path with this continuation contradicts the pop test.
\end{proof}

\subsection{Attaching the Remaining Subtrees}

Let $U$ be the vertex set of the partial tree and $A=V\setminus U$.
Order all arcs from $U$ to $A$ by increasing pop time of their tails,
breaking ties by arc identifier. Write these arcs as
$e_i=(u_i,v_i)$. Give each $v\in A$ the label
\begin{equation}\label{eq:attach}
             \lambda(v)=\min\{i:v_i\reach_{G[A]}v\}.
\end{equation}
Every label exists, by taking the last vertex in $U$ on a path from $s$.
We compute them using \lemref{lem:static}(ii) on the reversed graph.

\begin{lemma}\label{lem:complete}
For every nonempty $A_i=\lambda^{-1}(i)$ the vertex $v_i$ reaches all
of $A_i$ inside $G[A_i]$. Attach any DFS tree of this subgraph rooted at
$v_i$ as a child of $u_i$ after its existing children. Attach these new
children in increasing label order at each tail.
The resulting ordered tree is a DFS tree of $G$ from $s$.
\end{lemma}
\begin{proof}
On a path witnessing~\eqref{eq:attach} every vertex has label at most
$i$. A smaller label anywhere would give the endpoint a smaller label,
so the path stays in $A_i$. In particular $v_i\in A_i$. In the augmented
tree the traversal of $U$ has exactly its original order, with the new
classes at $u$ visited just before its pop.

Consider an arc from an earlier vertex $x$ to a later incomparable vertex
$y$. If both lie in $U$, vertex $y$ was discovered after the pop of $x$,
contradicting \lemref{lem:pop}. If both lie in $A$, they cannot lie in
one class by the recursive DFS guarantee. Between classes the arc implies
$\lambda(y)\le\lambda(x)$, contrary to the order of the classes. If
$x\in U$ and $y\in A$, then $x$ is popped before the class of $y$
is visited, since $x$ and $y$ are incomparable. Thus $(x,y)$ precedes
the arc assigning $y$ its class, contradicting~\eqref{eq:attach}. Finally, if $x\in A_i$ and
$y\in U$, the arc $e_i$, a path to $x$ in $A_i$, and $(x,y)$ yield a
path forbidden at the pop of $u_i$. These are all cases of
\lemref{lem:dfs}.
\end{proof}

\begin{proof}[Proof of \lemref{lem:reduction}]
At one depth of the recursion in \secref{sec:cycles}, each vertex
belongs to at most one search graph or one target set, and each arc
is used in at most one instance. There are $O(n/L)$ operations. In the final
search each extension discovers a new
cycle, so there are $O(g)$ path queries and deactivations. The stack
implementation of \secref{sec:temp} applies also to this search.
The classes in~\eqref{eq:attach} lie outside all cycles. Their SCCs have
size at most $2B$, so \lemref{lem:small} applies concurrently to all
classes. The path reductions, separator computations, and final static
searches have the asserted bounds by disjointness at each depth.
Equations~\eqref{eq:g} and~\eqref{eq:q} give the result.
\end{proof}

\section{Answering Path Queries}\label{sec:paths}

Sections~\ref{sec:paths} and~\ref{sec:exits} prove \lemref{lem:queries}.
Here we construct the decomposition, maintain reachability to the
targets, and reduce each query to paths inside the leaves.
\secref{sec:exits} specifies the choices inside these leaves and proves
the work and depth bounds.

\subsection{Decomposing the Search Graph}

Fix one instance $(F,T)$ of Definition~\ref{def:query}. At the start of
a query the unused graph consists of the vertices of $F$ absent from
earlier answers, the active targets, and all arcs among these vertices.
The maintained graph may omit some additional vertices. These are
suffixes of cycles on which a path has used only a prefix. By
\lemref{lem:skip}, each omitted vertex is nonlive and its omission
preserves all reachability answers.

Construct a rooted tree $\calT$ of vertex subsets as follows. The root
represents $V(F)$ and has no separator. Its ordered list initially consists
of the SCCs of $F$ in topological order. For each SCC $U$ of size greater
than $M$, compute a balanced cycle $C_U$ using Corollary~\ref{cor:ordinary}
and form the ordered list of SCCs of $F[U]-C_U$. Recurse on the SCCs of
size greater than $M$. In each list, combine each maximal consecutive
sequence of SCCs of size at most $M$ into a single leaf $Z$. These leaves
and the recursively treated SCCs are the children of the node. The cycles
are removed only for forming the decomposition. They are present when the
algorithm starts. We identify nodes with their vertex sets, distinguishing
the root from its child when there is just one initial SCC.

\begin{lemma}\label{lem:decomp}
The tree has height $O(\log n)$. Across all instances there are
$K=\Ot(n/M)$ separator cycles. Each leaf $Z$ may have more than $M$
vertices, but every SCC of $F[Z]$ has size at most $M$. A directed
path in a node avoiding its separator cycle visits the children in
nondecreasing order, also after deletions. The decomposition and a
balanced cycle in each initial leaf SCC can be computed in
$\Ot(m+n)$ work and $\Phi(n)+\Ot(B)$ depth \whp{}
\end{lemma}
\begin{proof}
At each descent from a node with a separator, the size of any SCC
on which we recurse falls by at least a factor of two. At a fixed depth
the nodes with cycles are disjoint and each has size greater than $M$.
This gives the bound on $K$. The claims about the leaves and order follow from
condensation order. Deletions cannot introduce a backward arc. The
initial SCC order of $F$ takes $\Phi(n)$ depth by \lemref{lem:static}.
All subsequent calls are inside initial SCCs of size at most $2B$.
At each level, process disjoint SCCs in parallel. By
Corollary~\ref{cor:ordinary} and \lemref{lem:static}, this costs
$\Ot(B)$ depth and work near-linear in the sum of the graph sizes.
Summing over the levels proves the bounds.
\end{proof}

The term \emph{leaf} refers to a group $Z$ of small SCCs. A node
carrying a separator cycle $C_U$ is treated separately even if it has
no children. Each $C_U$ is fixed and remains intact until deleted in full.
The cycles in leaf SCCs are recomputed as described in \secref{sec:exits}.

\subsection{Reachability Through Separator Cycles}\label{sec:aux}

We describe the reachability information for one node $U$ with a
present cycle $C_U$. Suppose that a search inside $U$ can finish by
taking any of a set of designated arcs out of $U$ or to targets.
Equivalently their tails are marked. Let $\chi_U(v)$ denote reachability
to a mark in $U$, and let $\chi_U^-(v)$ denote the same bit in $U-C_U$.
For $v\notin C_U$, let $R_U(v)$ indicate that $v$ can reach $C_U$ in
$U$, stopping at the first contact. All vertices of $C_U$ have the
same bit $\chi_U(C_U)$. This bit is true exactly when a mark lies on the
cycle or an arc from the cycle goes to a vertex with $\chi_U^-=1$. We have
\begin{equation}\label{eq:or}
         \chi_U(v)=\chi_U^-(v)\ \lor\ \bigl(R_U(v)\land \chi_U(C_U)\bigr)
              \qquad(v\in U\setminus C_U).
\end{equation}
Indeed, consider the last contact of a successful path with the cycle.
Conversely, any first contact can reach any departure along the cycle.
For a deleted cycle take $R_U=\chi_U(C_U)=0$. At the root only the avoiding
case $\chi_U^-$ is needed.

The values of $\chi_U^-$ can be described by processing children in reverse
order. Inside a child, preserve the inherited marks and mark the tails
of arcs to later children whose heads have a true bit. The same rule with
arcs into $C_U$ as the designated arcs gives $R_U$. Thus $R_U$ is independent
of the choice of marks
in any enclosing subproblem.

\paragraph{Auxiliary graphs.}
We implement the entire ordered list of children by one graph, avoiding
a sequential traversal of the list. For the root $A$ construct an
auxiliary graph $H_A$ on the decomposition below it, with arcs to active
targets as the designated exits. For each node $A$ with a cycle construct
another graph $H_A$ on the decomposition of $A-C_A$, with the arcs into
$C_A$ as the designated exits. It computes $R_A$. Its designated exits disappear
when $C_A$ is deleted. A node below $A$ uses the marks appropriate to
this particular $H_A$. Only the bits $R_U$ are shared between graphs.

The domain of $H_A$ is $A-C_A$, with $C_A=\varnothing$ at the root.
Designated exits are represented by marks. All other arcs considered
have both endpoints in this domain.
\begin{enumerate}[leftmargin=1.9em]
\item Each leaf keeps its original vertices and internal arcs. For each
proper descendant $U$ with a cycle, create a vertex $p_U$ and input
vertices $i_U(v)$ for $v\in U-C_U$. The entry for $v$ in $U$ is $p_U$
if $v\in C_U$ and $i_U(v)$ otherwise. In a leaf the entry is $v$ itself.
The entry at the top of $H_A$ is the entry in the child containing $v$.
\item Give $i_U(v)$ an arc to the entry for $v$ in its child and an arc
to $p_U$ precisely when $R_U(v)=1$. The latter bit is supplied by $H_U$.
\item Represent each original vertex $v$ by its leaf vertex, or by $p_U$
if it is on $C_U$. Put a mark at the representative of each designated
exit tail, with a count if there are several. Ignore arcs internal to
one cycle. For any remaining original arc $(u,v)$ outside a single leaf,
let $P$ be the lowest common ancestor of the nodes representing its two
endpoints, treating $A$ as a root without a cycle in this graph. If
$v\in C_P$, omit this arc here since $H_P$ accounts for it. Otherwise
add an arc from the representative of $u$ to the entry for $v$ in the
child of $P$ containing $v$. Store the original endpoints.
\end{enumerate}

\begin{lemma}\label{lem:aux}
Reachability from the entries in $H_A$ gives the specified bits for
every $A$. The only nonsingleton SCCs in $H_A$ are copies of SCCs inside
leaves. Over all $A$ and all instances, the graphs have $\Ot(n)$ vertices
and $\Ot(m+n)$ incidence volume. Each batch of deletions is implemented
by one pass through the depths of $\calT$ from deepest to shallowest.
\end{lemma}
\begin{proof}
In a node $U$, order the inputs first, then $p_U$, then the children
recursively in their fixed order. Every arc outside the interior of a
leaf goes forward. In particular the arcs out of $p_U$ into its children
test continuations avoiding $C_U$. By induction on the decomposition
and reverse child order, the first option at an input computes $\chi_U^-(v)$.
The vertex $p_U$ tests precisely the possible last departures, and the
second option at an input implements the other term of~\eqref{eq:or}.
This proves the claim for all entries, including entries that are not
heads of any particular arc.

Each original vertex lies in $O(\log n)$ graphs with at most $O(\log n)$
input vertices in each. An original arc has at most one representation
per graph, including its possible role as a designated exit. Marks are
stored by counts at their tails. No additional vertex is needed for each
arc. The lists are constructed by sorting ancestor information and
examining arc endpoints.

All bits are monotone under deletions. A lost $R_U(v)$ removes just the
corresponding input arcs in ancestor graphs. Deleting $C_U$ removes $p_U$
and its incident arcs in enclosing graphs, and all marks in $H_U$.
Inputs for surviving vertices off $C_U$ remain. A deleted vertex loses
all its copies, and target deactivations remove the corresponding marks.
A mark with several sources disappears only when its count reaches zero.
Keep lists of original witnesses, replacing a removed representative by a
remaining one if needed. Update the graphs at each depth in parallel
using \lemref{lem:dec}. The only bits required from another depth are
$R_U(v)$ for proper descendants $U$, so one pass in decreasing depth
suffices. \lemref{lem:counts} establishes the bound on internal changes.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Constructing a Simple Path}\label{sec:prefix}

Algorithm~\ref{alg:answer} constructs a path in segments. Each segment
starts at a live vertex and ends at its first contact with a separator
cycle or an active target. Begin at the entry of the starting vertex in
the root graph. At an input in $U$, take the child entry if it can
reach a mark. Otherwise continue at the entry for the same vertex in
$H_U$ to approach $C_U$. In a leaf, use a simple path to any exit
certified in the current graph and follow its original arc. Test the
stopping condition on the original head, even when the auxiliary arc
points to an input at a higher level. If the starting vertex lies on a
separator cycle, the segment consists of that vertex alone.

\begin{lemma}\label{lem:extend}
The segment just described is a prefix of a simple path to an active
target in the current graph.
\end{lemma}
\begin{proof}
First consider expanding a complete recursive witness without stopping
at the first cycle. A path through an ordered list of children does not
return to any child it has left. Suppose the avoiding option at $v$ fails
and $C_U$ must be used. Every vertex of the approach before first
contact has $\chi_U^-=0$. Otherwise $v$ would have a path to a mark avoiding
$C_U$. After a last departure witnessing $\chi_U(C_U)$ all remaining
vertices inside $U$ have $\chi_U^-=1$, or the departure goes directly out of
$U$. Thus the approach and continuation are disjoint. Join them by
the simple directed interval of the cycle between the contact and the
departure. Induction gives a simple witness for any permitted choices
inside the leaves. Truncation at the first contact with a separator cycle proves the
claim.
\end{proof}

\begin{procedure}{alg:answer}{Reporting a path from a live vertex $x$}
\begin{steps}
\item Start with an empty output path.
\item Find a segment from $x$ to the first separator cycle or active target.
Append the segment except for the last vertex $y$.
\item If $y$ is a target, delete the used vertices of this segment, update
the bits, append $y$, and finish.
\item Otherwise let $C$ be the cycle containing $y$. Delete the used
vertices of this segment and all of $C$ in one batch. Update reachability.
\item Order $C$ from $y$ following its direction. Find the last vertex
$z$ with an arc to a remaining live vertex or active target $w$. Append
the interval from $y$ through $z$.
\item If $w$ is a target, append $w$ and finish. Otherwise set $x=w$ and
return to step 2, using $(z,w)$ as the next arc.
\end{steps}
\noindent Recompute balanced cycles in affected leaf SCCs only after the
path has been completed.
\end{procedure}

\begin{lemma}\label{lem:skip}
Algorithm~\ref{alg:answer} returns a simple path. Its deletions of unused
cycle vertices do not change any reachability answer in
Definition~\ref{def:query}.
\end{lemma}
\begin{proof}
At step 5 a departure exists. Take the last contact with $C$ of the
simple continuation in \lemref{lem:extend}. Its remaining suffix avoids
both the reserved prefix and $C$. Thus the selected departure has
a continuation disjoint from all vertices already used. Each segment
is simple, and we delete its used vertices before starting the next
segment.

Consider the suffix of $C$ after $z$ in the order starting at $y$.
If a vertex of that suffix could reach a target while avoiding the
used prefix, take the last contact with the suffix on such a path.
Its next arc would have been a viable departure strictly later than
$z$. Thus all skipped vertices are nonlive after reserving the prefix.

For several such suffixes, restore them for the proof in reverse order
of deletion. When restoring one suffix, previously deleted suffixes from
earlier steps are still absent. The later suffixes already existed when
this one was removed. All other changes since then only deleted vertices
or targets. Hence the restored suffix is still nonlive. Restoring a set
that cannot reach a target changes no other liveness bit. The argument
also applies across queries and handles a one-vertex cycle.
\end{proof}

\subsection{Reporting a Segment in Parallel}\label{sec:report}

To report the segment in parallel, we maintain a forest in which
each successor records one choice in the preceding construction. In each
$H_A$ use one record for every current live SCC of
a leaf. Its successor specifies an original arc taking it to a later
SCC, to another entry, or to a designated exit. The tail of this arc
may be reached through intervening SCCs. \secref{sec:exits} specifies
the choice and how to expand it. Store both original endpoints. An
incoming reference to a vertex of a leaf identifies its current SCC
and retains the actual entry vertex.

At an input for a vertex off all separator cycles, use the preferred
child entry or the entry in the deeper graph $H_U$ as above. Stop upon
reaching an original vertex of a separator cycle or a target. Thus no reporting
input is needed for a vertex on a separator cycle. Its Boolean inputs
are still present in the reachability computation. Direct each stop to
a common root with its stopping data attached to the last edge.

Each step moves forward in the order of a graph, moves to a strictly
deeper starting node, or stops. There is no directed cycle, and each
record has at most one successor. The underlying undirected graph is
a forest. Report the path from the requested record to the root. The
entry of each visited SCC is given by the preceding arc, or by the
query vertex for the first one. Thus all local path computations on
this segment can be made concurrently. Only successors up to the first
stop are used.

\begin{lemma}\label{lem:report}
For $N$ available record identifiers, a batch of $k$ successor changes
and the reporting of a path of $d$ successor edges take
$\Ot(1+k+d)$ work and polylogarithmic depth, provided $N$ is polynomial
in $n$. The total number of reported edges over all path queries is
$\Ot(n+q)$.
\end{lemma}
\begin{proof}
The dynamic forest implementation is in \appref{app:forest}. For the
second assertion, a leaf SCC reported by a successor contributes a
distinct original entry to the returned path. Between consecutive
moves along original arcs there are only $O(\log^2 n)$ input and graph changes,
by the height of $\calT$. A stop either deletes a different separator
cycle or finishes a query. Summing over queries gives the bound.
\end{proof}

\section{Choosing Outgoing Arcs and Bounding the Work}\label{sec:exits}

Call a maximal nonempty part of the output path contained in a leaf
$Z$ a visit to $Z$. A segment of Algorithm~\ref{alg:answer} visits
each leaf at most once. Before its last vertex it avoids all separator
cycles and follows the order of the children at every node. Throughout
a visit the path stays in one auxiliary graph $H_A$, since a change
of auxiliary graph occurs only at an input outside the leaf.

\subsection{First and Repeated Visits to a Leaf}

\begin{lemma}\label{lem:returns}
For a fixed leaf $Z$, the number of visits to $Z$ other than the first
visit in each query is $O(\log n)$ over the entire sequence of queries.
\end{lemma}
\begin{proof}
In a path that avoids all separator cycles on the ancestor chain of $Z$,
a departure from $Z$ followed by a return would go backwards in the
child order of some ancestor. Here we use that $Z$ consists of consecutive
SCCs. Leaving the initial SCC and returning to it is also impossible.
Hence, between consecutive visits of one query to $Z$, the path uses an
ancestor cycle. It is deleted permanently. These intervening portions
for a fixed leaf are disjoint, and there are $O(\log n)$ ancestors.
\end{proof}

At the start of a query keep a balanced cycle in every SCC of every
leaf. At the first visit to $Z$ its internal graph has not changed
during the query, although some of its outgoing arcs may no longer lead
to a target. Thus its balanced cycles can still be used. At a repeated
visit we use static paths and do not require these cycles. We recompute
the cycles only at the end of the query. SCCs and reachability bits, on
the other hand, are updated after every segment.

\subsection{A Decreasing Set of Outgoing Arcs}\label{sec:choice}

Fix a leaf $Z$ and a graph $H_A$ containing it. For this subsection,
regard each arc from $Z$ to a live external entry or to an active
designated exit in $H_A$ as an arc to a sink. Test liveness at its
specified entry, which need not be its entry in the root graph.
Retain the identity of each original arc.

For each live SCC we maintain a set $S$ of vertices that formed an SCC
at some earlier time, possibly the current time. Initially use the SCC
itself. While there is a live SCC $H\subseteq S$ with $|H|>|S|/2$,
associate $S$ with this unique $H$. After a deletion, call the SCCs remaining
inside $H$ its children.
The child larger than $|S|/2$ inherits $S$ if it exists and is live.
Each other live child starts a new set consisting of its own vertices. Retire $S$ if
it has no inheriting child or loses liveness. This rule applies also
when a deletion leaves just one smaller SCC. For any fixed vertex,
the sets $S$ ever containing it in $H_A$ form a nested chain of length
$O(\log n)$, since every new set inside an older one has at most half
its size. A nonlive component never becomes live.

At creation, store the outgoing arcs $\partial S$ of $S$ in the leaf,
including arcs to the available sinks. This set of original arcs
remains fixed during the lifetime of $S$. Write $S'$ for its
surviving vertices. The set of eligible arcs is
\begin{equation}\label{eq:eligible}
 E_S=\{(u,v)\in\partial S:\ u\in S',\ H\reach_{F[S']}u,\
                  v\text{ is live or is an available sink}\},
\end{equation}
where an arc and its endpoints must still be present. We write
$H\reach_{F[S']}u$ if a vertex of $H$ reaches $u$ in $F[S']$.
Any successful route from $H$ must leave $S$, so $E_S$ is nonempty.
Since the inheriting SCC is contained in its predecessor, every
path from it to an eligible tail was also available to the predecessor.
The head condition can only be lost. Thus $E_S$ only shrinks. In particular
an arc made external to $H$ by a
split inside $S$ does not become a new candidate.

Assign the arcs of $\partial S$ a private uniform permutation,
independent of all randomness used to maintain reachability. Use the
first eligible arc $e_H=(u,v)$ in this permutation for the successor of
$H$. Renew the permutation independently whenever this successor is
followed and $S$ survives. The successor points directly to the record
for $v$ or to the corresponding stop, retaining the original arc. This
choice is made before the entry into $H$ is known.

\begin{lemma}\label{lem:expand}
For every reported successor of $H$ with entry $x\in H$ there is a simple
path from $x$ to $u$ in $F[S']$. The paths for all reported successors
in a segment, together with their selected outgoing arcs, can be
concatenated without repeating a vertex.
\end{lemma}
\begin{proof}
Existence follows from strong connectivity in $H$ and~\eqref{eq:eligible}.
No path inside the leaf can leave $S$ and return, since $S$ was an SCC
before deletions. In a topological order of the current leaf SCCs, with
external exits as sinks, each path to $u$ uses SCCs from the successor's
source SCC inclusive to its destination SCC exclusive. The destination is
strictly later. These intervals are disjoint along the reported sequence
even when the sets $S$ overlap. Distinct leaves in a segment are visited
in order, and \lemref{lem:extend} applies to the resulting simple paths.
\end{proof}

\subsection{Constructing the Path on a First Visit}

Suppose the current segment makes the first visit of its query to $Z$.
Let $x$ be the entry into a reported $H$. In $H$ start at $x$, follow
a simple path to the first contact with its prepared balanced cycle, and
traverse this cycle without closing it. Let $Q=(v_1,\ldots,v_\ell)$ be
the resulting simple path. We have $v_1=x$ and every SCC of $H-Q$ has
size at most $|H|/2$. Use fixed identifiers or independent randomness
to choose $Q$, without consulting the outgoing choice at $H$.

For $e=(u,v)\in E_S$ define
\begin{equation}\label{eq:ranke}
  r(e)=\max\{j:\text{there is a path from $v_j$ to $u$ in $F[S']$
                            meeting $Q$ only at $v_j$}\}.
\end{equation}
The index exists by considering the last contact with $Q$ on a path
from $x$ to $u$ (Figure~\ref{fig:rank}). A path of length zero is allowed. For the chosen arc
$e_H$, use the prefix $Q[1,r(e_H)]$, a path witnessing~\eqref{eq:ranke},
and then $e_H$. If $u\in Q$, the index is its position. Otherwise,
one reverse search from $u$ in $F[S'-V(Q)]$ and inspection of the arcs
out of $Q$ find the latest departure and a witness. Only the index
of the selected arc is computed.

\begin{lemma}[Surviving arcs]\label{lem:ranks}
If $S$ still has an associated large SCC after deletion of the segment,
every surviving eligible arc $f$ satisfies $r(f)>r(e_H)$, with both
indices evaluated by~\eqref{eq:ranke} before the deletion.
\end{lemma}
\begin{proof}
Let $H'$ be the surviving large SCC. Since $H'\subseteq H$ and
$|H'|>|S|/2\ge |H|/2$, balance implies that $H'$ meets $Q$.
Strong connectivity of $H'$ and eligibility of $f$ give a path from
a vertex of $H'\cap Q$ to the tail of $f$ inside the surviving part of $S$.
All surviving vertices of $Q$ have index larger than $r(e_H)$. The last vertex of $Q$ on this
path certifies a larger index for $f$ in the old graph. Further deletions
can only eliminate more candidates.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.85cm,>=Stealth,font=\small]
 \tikzset{vert/.style={circle,fill=white,draw,inner sep=1pt,minimum size=6mm},
 edge/.style={->,semithick},used/.style={draw=blue!55!black,line width=1.1pt}}
 \draw[rounded corners=6pt,draw=black!55] (-.65,-1.52) rectangle (8.85,1.93);
 \node[anchor=north west] at (-.57,1.90) {$S'$};
 \node[anchor=east] at (-.7,0) {$Q$};
 \foreach \j in {1,...,7}{
   \node[vert] (v\j) at (1.12*\j-1.1,0) {$v_{\j}$};}
 \foreach \i/\j in {1/2,2/3}{\draw[edge,used] (v\i)--(v\j);}
 \foreach \i/\j in {3/4,4/5,5/6,6/7}{\draw[edge] (v\i)--(v\j);}
 \node[vert] (u) at (8,1) {$u$};
 \node[vert] (w) at (8,-1) {$w$};
 \draw[edge,used] (v3) to[out=66,in=180] (u);
 \draw[edge,used] (u)--(9.75,1) node[right,black] {$e_H$};
 \draw[edge,dashed] (v6) to[out=-65,in=180] (w);
 \draw[edge,dashed] (w)--(9.75,-1) node[right] {$f$};
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},blue!55!black]
  (-.27,-.52)--(2.54,-.52) node[midway,below=5pt]{deleted prefix};
 \node[anchor=south] at (5.62,.38) {$v_6\in H'$};
\end{tikzpicture}
\caption{The rank argument when $r(e_H)=3$. Curved arcs represent paths
with interiors off $Q$. The solid blue route is used. A surviving walk
to the tail $w$ of $f$ with last contact $v_6$ certifies $r(f)\ge6$.
Only the relevant paths are shown.}
\label{fig:rank}
\end{figure}

At a repeated visit to $Z$, follow the selected successors and use
a static search in $F[S']$ to find any simple witness from
\lemref{lem:expand}. Renew the permutation after use as before.
\lemref{lem:returns} bounds these visits independently of the indices.

\subsection{Bounding the Number of Successor Uses}\label{sec:prob}

\begin{lemma}\label{lem:uses}
Simultaneously for all sets $S$ in all leaf copies, the number of times
the successor associated with $S$ is used is $O(\log n)$ \whp{}
\end{lemma}
\begin{proof}
Use independent permutations for different sets, copies, and renewals.
First consider exact static searches and exact reachability bits. Expose
successors in their order along the reported path. The history consists
of the decisions in the original graph, previously followed successors, and exact
public answers. It excludes untraversed successors, private ranks,
maintenance of the reporting forest, and execution times.

We justify that the choice from $E_S$ is uniform just before it is
exposed. Since the last renewal, the decision to enter the present SCC
is determined by earlier choices on the path and exact bits. If a previous
expansion passed through this SCC without following its successor, that
expansion ignored its choice. The operations deciding eligibility test
only the graph and exact reachability. Thus, until the first use, changing
the private order of $S$ changes neither this history nor the current
eligible set. The entry and the rule for constructing $Q$ are independent
of this order as well. One can therefore expose $Q$ before the selected
arc. This argument applies successively along the path. Reporting the
whole path by a forest query and expanding it in parallel gives the same
distribution, by \lemref{lem:expand} and the restriction on what the
caller sees.

Condition on the history at the creation of $S$. Let $X_i$ be the
number of eligible arcs just before the $i$th use of $S$ on a first
visit to the leaf in a query. Put $X_i=0$ if that use never occurs.
At an actual use, condition on the history just before exposing the
successor, including the path $Q$. At least half the eligible arcs
have index at least a median of the indices. For any such choice,
\lemref{lem:ranks} gives $X_{i+1}\le X_i/2$, including ties at the median
and retirement of $S$. All other choices give $X_{i+1}\le X_i$.
Repeated visits and intervening updates can only remove candidates.
Averaging over these histories and using $X_{i+1}=0$ when $X_i=0$
gives
\begin{equation}\label{eq:tail}
  \E X_{i+1}\le \tfrac34 \E X_i,\qquad
  \Pr[X_i>0]\le \E X_i\le |\partial S|(3/4)^{i-1}.
\end{equation}
This estimate never conditions on a future visit. The nesting bound
and the number of copies give a polynomial upper bound on the number
of sets created in a run. Apply the estimate conditionally at each
creation and take a union bound. This covers all first visits.
\lemref{lem:returns} adds at most $O(\log n)$ repeated visits for each $S$.
\end{proof}

\begin{remark}\label{rem:star}
The restriction on the caller in Definition~\ref{def:query} is essential
to this argument. In a bidirected star give every leaf an arc to the
same target. A caller seeing the selected arc in advance could enter at
its tail. The rank would be one and only that leaf would be deleted.
The center could then participate in a linear number of such deletions
before its SCC loses half its vertices. The searches of \secref{sec:dfs}
select entries using only already reported data.
\end{remark}

\subsection{Total Work Across the Auxiliary Graphs}\label{sec:volume}

Index the reported successors of leaf SCCs by $j$ in order of use,
and write $S_j$ for the corresponding sets, with repetitions. Put
$\ell_n=\ceil{\log(2n)}$. A vertex belongs to
$O(\ell_n)$ auxiliary graphs and to $O(\ell_n)$ nested sets in each.
By \lemref{lem:uses}, the following two bounds hold with high probability.
\begin{equation}\label{eq:charges}
   \sum_j |S_j|=O(n\ell_n^3),\qquad
   \sum_j\vol(S_j)=O((m+n)\ell_n^3).
\end{equation}
Here volume uses degrees in the initial instance, including target
arcs. These sums include simultaneous searches on overlapping sets.

\begin{lemma}\label{lem:counts}
For every leaf vertex, its SCC is counted in the sense of
\lemref{lem:dec} in at most $O(\log^3 n)$ batches \whp{} The same bound holds
in each auxiliary
graph and in each reversed subgraph used for~\eqref{eq:eligible}.
\end{lemma}
\begin{proof}
An internal change in a leaf SCC is due to deleting a vertex of a reported
path. The deleted vertex belongs to the set $S_j$ of an expansion, even
when the successor used for the expansion bypasses the record of that
vertex's SCC. The entire old SCC
containing that vertex lies in $S_j$, since a current SCC cannot cross
the boundary of a former SCC. Charging each vertex of the old SCC to
that use gives the per-vertex count underlying~\eqref{eq:charges}.

In the auxiliary graphs the nonsingleton SCCs are exactly the copies of
nonsingleton leaf SCCs.
The additional singleton vertices have no internal arcs and are deleted
at most once. A path in a leaf between vertices of a former SCC cannot
leave that former SCC and return. Thus the SCCs of the surviving induced
graph on $S$ are exactly the corresponding current leaf SCCs. Reversal
preserves them. A target change in a reversed graph is not an internal
change. These assertions hold regardless of which graph supplied the
chosen route.
\end{proof}

\paragraph{Maintaining eligibility.}
For each $S$ keep a reversed instance of \lemref{lem:dec} on $F[S']$,
marking the vertices of the large SCC $H$ as targets. These targets
only disappear. Its bits answer the tail tests in~\eqref{eq:eligible},
and $H_A$ supplies the head tests. Process the auxiliary graphs before
updating the reversed instances. The root graph includes the SCCs of
the leaves even when they are nonlive. It supplies the SCC partition
needed for assigning $S$. Newly created instances on disjoint children
of one copy are initialized concurrently. Across all copies their total
initial vertex count is $\Ot(n)$ and their incidence volume is
$\Ot(m+n)$, by nesting. There is no use of a chosen exit in determining
any of these exact bits.

\paragraph{Maintaining successors.}
Store $E_S$ in an ordered set keyed by the private permutation.
Copy the boundary incidences at creation. Between renewals an eligible
arc can disappear at most once, and we find a new minimum only after
the old one is lost. Over the lifetime of $S$ any individual candidate
is lost at most once. Rebuilding the order upon use costs $\Ot(\vol(S))$
work and polylogarithmic depth. For each original head vertex keep the incoming
references, indexed by the actual entry vertex and the selected arc.
When an SCC splits, redirect those references to the correct new records
by scanning the incoming lists of the old SCC. Each current SCC can use
the identifier of its least vertex in its copy. A change of successor at a
record requires no change to its incoming references. To renew an order,
first discard ineligible arcs and sort the remaining candidates by fresh
independent priorities. This gives precisely the restriction of a new
uniform permutation of the original boundary.

Input choices change on losses of bits. Other changes of successors are
charged to lost arcs, renewed orders, deleted records, or redirections
at a split. Each original incidence has only polylogarithmically many
copies. Each scan of the incoming references of a split SCC can be charged
to the use that caused its split, by \lemref{lem:counts}. The second
sum in~\eqref{eq:charges} counts incidences at both endpoints, including
high-degree heads. Consequently the total number
of forest edits and the work of generating them are $\Ot(m+n)$.

\subsection{Total Depth and Probability of Success}\label{sec:randomness}

\begin{proof}[Proof of \lemref{lem:queries}]
Construct the decomposition and the initial balanced cycles as in
\lemref{lem:decomp}. Use the auxiliary graphs and the successor forest
to execute Algorithm~\ref{alg:answer}. Correctness follows from
Lemmas~\ref{lem:aux}, \ref{lem:extend}, \ref{lem:skip}, and~\ref{lem:expand}.

\paragraph{Batches.}
Every segment either encounters a fixed separator cycle and deletes it
or finishes a query. The outgoing incidences of a deleted cycle are
scanned in parallel once, to select its last viable departure. Including
initialization, final segments, and deactivations, there are at most
\begin{equation}\label{eq:batches}
                b=O(1+q+K)=\Ot(1+q+n/M)
\end{equation}
successive batches. Since $q+n/M=O(n^{1-\gamma})$, this is at most $n$ for
all sufficiently large $n$. Simultaneous instances can advance by one segment at a
time, processing only nonempty lists. By \lemref{lem:counts} we can use
\lemref{lem:dec} at each depth of $\calT$, then on the collection of
reversed instances. There are $O(\log n)$ sequential collections per
batch, each satisfying the aggregate bound over the entire sequence.
Taking internal slack smaller than $\eta$, the total work is
$\Ot_\eta(m+n)$ and the total depth is
$O_\eta(n^{1/2+\eta}\sqrt{1+q+n/M})$.

\paragraph{Path computations.}
For a segment $i$, let $z_i$ be the maximum $|S_j|$ among its expansions,
or zero if none. Each expansion uses a constant number of static searches.
They can be made concurrently by \lemref{lem:expand}. The first sum
in~\eqref{eq:charges} gives $\sum_i z_i=\Ot(n)$, so
$\sum_i\sqrt{z_i}\le\sqrt{b\sum_i z_i}=\Ot(\sqrt{bn})$.
The second sum pays for all incident scans. This gives the same aggregate
bounds for expansions. \lemref{lem:report} and the successor update
bounds cover reporting.

\paragraph{Recomputing cycles.}
Mark each SCC of the partition at the start of the query when one
of its vertices is first deleted. At the end, collect its surviving descendants and recompute
their balanced cycles concurrently. Keep the cycles of all other SCCs.
At its first deletion the starting SCC is still intact, so the use
causing that deletion pays for scanning its entire initial vertex list.
The lists can be collected by the starting SCC identifiers, without
inspecting any unchanged SCC. The work is near-linear by~\eqref{eq:charges}.
Each descendant
has at most $M$ vertices. Corollary~\ref{cor:ordinary} bounds the total
depth by $\Ot(qM)$. No intermediate recomputation is required because of
the rule for repeated visits. In particular, one query that encounters
many separator cycles incurs this depth cost just once.

\paragraph{Independence.}
Define an ideal execution with exact static distances, SCCs, and liveness
bits. Resolve ties in the original graph by identifiers or independent randomness.
Use separate random bits for the exit permutations, for the internal
orders of the decremental algorithm, and for its private ranks.
\lemref{lem:uses} applies to the ideal execution. Conditional on its
history of paths and updates, the update lists of all decremental instances are
independent of their private ranks. Also fix the SCC orders used for their
decompositions. These orders
are computed directly from the instances, independently of the ranks. This is
the conditioning required by \lemref{lem:dec}. The
implementations of the reporting forest and the private label updates
reveal no extra information to the caller.

For the actual execution, couple each randomized search to the exact
answers up to its first failure. The number of calls is polynomial
even under the trivial bounds of one deletion per used vertex and a
polynomial number of records per update. Amplify the static searches as
in \appref{app:static} and take a union bound, also over the sampling and
permutation estimates. Combining the preprocessing, update, expansion,
and recomputation costs proves~\eqref{eq:query}.
\end{proof}

\section{Decremental Reachability}\label{sec:dec}

This section proves \lemref{lem:dec}. We first treat a fixed hierarchy
of consecutive blocks of a DAG. Sections~\ref{sec:keys}--\ref{sec:records}
give the update procedure and bound the number of label changes.
\secref{sec:refine} extends the argument to digraphs by grouping SCCs
and refining the hierarchy when they split. \secref{sec:schedule}
bounds the work and depth over the sequence of batches.

Let $0<\delta<1$ be a constant to be fixed at the end, and let
$f=\ceil{n^\delta}$. The same $n$ and $f$ are used in all instances.
Batches list each deletion once. An SCC is identified by its least
vertex. A deleted vertex is kept internally as an isolated nontarget
and excluded from the reported partition. Its
identifier still occupies a position in the hierarchy. We account for a
vertex deletion by its incident arc deletions and the loss of its
target, if present.

\subsection{Blocks and Labels}\label{sec:keys}

In a DAG recursively partition a topological order into at most $f$
consecutive blocks of as nearly equal size as possible, until each
block is a singleton. The root contains the whole graph. The height
$h$ is $O(1+1/\delta)$, also for graphs with $\Ot(n)$ vertices. A
path that leaves a block cannot return to it. The arguments for a
fixed hierarchy below require only this property and the forward
order between children.

Give each initial target an additional arc to a common sink outside
the hierarchy. This
arc is present while the target is active. For a block $U$ the possible
exits are these target arcs at vertices in $U$ and all original arcs
leaving $U$. A removed or unusable exit has key $\infty$. For $v\in U$
define $L_U(v)$ to be the least key of an exit whose tail is reachable
from $v$ inside $U$, with $\min\varnothing=\infty$. At the root the
present target arcs have key zero. Thus the root stores just the
desired reachability bit per vertex.

For a child $A$ of $U$ assign a uniform random permutation $\pi_A$
of its possible exits, independently for each child. For an exit $e$
of $A$ define its base value by
\begin{equation}\label{eq:base}
 \base_A(e)=
 \begin{cases}
  \infty & \text{if $e$ has been removed},\\
  \key_U(e) & \text{if $e$ is an exit of $U$},\\
  L_U(w) & \text{if $e=(u,w)$ goes to another child of $U$}.
 \end{cases}
\end{equation}
A finite key in $A$ is the lexicographic pair
$\key_A(e)=(\base_A(e),\pi_A(e))$. An infinite base gives the single
key $\infty$. In a nonroot block, distinct ranks ensure that every finite
label identifies a unique exit. The hierarchy has constant height,
so each key takes $O_\delta(1)$ words.

\begin{lemma}[Projection]\label{lem:project}
For $v\in A$, removing the last rank of $L_A(v)$ gives $L_U(v)$, where
$\infty$ projects to $\infty$.
\end{lemma}
\begin{proof}
If $L_U(v)=\infty$, a reachable child exit with finite base would
extend to a reachable exit in $U$, which is impossible. Otherwise a
route to a minimizing exit in $U$ either reaches that exit inside
$A$ or first leaves $A$ on a cross arc. In the latter case its continuation
can be replaced by a minimum route from the head, which cannot return
to $A$. Thus a reachable child exit has base value at most the parent
minimum. Conversely each finite reachable base in~\eqref{eq:base}
extends to a route of that value in $U$. Taking the minimum proves
the equality.
\end{proof}

Initialize the root and then the levels from top to bottom, applying
\lemref{lem:static}(ii) in each block with the minimum exit key at
each tail. Blocks at one level are disjoint. For each nonroot block
store, for every finite minimizing exit, the list of vertices assigned
to it. Also keep incoming cross arcs indexed by head and occurrences
of inherited exits along the chain of blocks containing their tail.

\subsection{Changes to Exit Keys}

Fix a nonroot block $A$. Keep its internal arcs fixed and let some
exit keys increase, possibly to $\infty$. For each such exit take its
old list of vertices. Write $Z$ for the union of the lists.

\begin{lemma}\label{lem:unchanged}
The set of vertices whose label changes in $A$ is exactly $Z$.
For every vertex outside $Z$, all its labels at descendants of $A$
are unchanged as well.
\end{lemma}
\begin{proof}
Every key is nondecreasing, so a vertex whose minimizing exit keeps
its key retains its label. If the key of its minimizing exit increases,
all other keys already exceeded the old minimum, by uniqueness.
The new minimum is therefore strictly larger. A vertex formerly
labeled $\infty$ retains that label.

For $v\notin Z$ with finite label, consider any old optimal route from
$v$ to its exit in $A$. Every intermediate vertex on the route has the
same minimizing exit. A better continuation at such a vertex would
improve the value at $v$. This argument is valid also in a cyclic block,
since a walk can be shortened to a path. Hence the route avoids $Z$.

Now take an old optimal route in any descendant containing $v$. Extend
it at successive block boundaries by minimizing continuations as in
\lemref{lem:project}. Its projection is an optimal route in $A$ and all
the intermediate vertices are outside $Z$. The final exit of $A$ still
has its old key. Along this witness the intermediate choices retain
their base values, successively from $A$ down the hierarchy, since
every crossing uses an unchanged parent label or inherited exit and
every internal arc remains. The same fixed ranks therefore still realize
the old descendant key. No smaller key can appear. An infinite label in
$A$ projects from infinite labels throughout, completing the proof.
\end{proof}

\paragraph{Recomputing the changed labels.}
Run a static minimum-label search on $A[Z]$, using the new exit keys
and treating every arc from $Z$ to $A\setminus Z$ as an exit with the
known label of its head in $A$. This computes the correct minima by
considering the first time a route leaves $Z$. For each lower level,
recompute labels only on its intersections with $Z$, using the now
correct parent values in~\eqref{eq:base}. For an arc to an unchanged
vertex in the same block use the value at that level. All blocks at
a level are processed concurrently.

At a searched vertex first reduce the boundary keys to one minimum.
The search contains only the vertices being recomputed and arcs between
them. High degree contributes to incident work but need not add search
vertices. A correction thus uses work near-linear in the number of
changed exit records and $\vol(Z)$, and depth $O_\delta(\Phi(|Z|))$.
When $Z$ is empty we only process the notices. We still pass a changed
inherited key down its entire chain, even if it is never minimal. Otherwise
a subsequent deletion could expose a stale key. The same rule applies to
changes of the base at a cross arc.

\subsection{Internal Deletions and the Order of Updates}\label{sec:sweep}

Given a batch in $U$, first update the interior of every child in parallel,
keeping its exit keys at their old values. Interpret an old exit as an
additional marked arc at its tail of the old value, even if its head has
just been deleted elsewhere. After these recursive calls, process the
children in reverse order. At the turn of $A$, all children to which
$A$ has outgoing arcs have their final parent values. Correct the exit
keys of $A$ once, including inherited changes and deleted cross arcs.
The projections of its labels are the final $U$-values inside $A$.
Algorithm~\ref{alg:update} gives the recursion.

\begin{procedure}{alg:update}{Updating a block $U$ in the old hierarchy}
\noindent\textbf{Input.} Internal deletions in $U$ and increases of its exit keys.
\begin{steps}
\item If $U$ is a leaf, compute its final labels for these data and return.
\item In parallel for every affected child $A$, recursively process its
internal deletions with the previous keys on all its exits.
\item Collect children with a changed projection or a pending exit change.
While the collection is nonempty, remove the last child $A$ in block order.
\begin{enumerate}[label=(\alph*),leftmargin=1.9em]
\item Compute the final keys of the affected exits of $A$ by~\eqref{eq:base}.
\item Apply \lemref{lem:unchanged} and recompute the changed labels in $A$
and its descendants by levels.
\item Compute the projections in $U$. Send changes along incoming cross arcs to earlier
children and insert those children into the collection.
\end{enumerate}
\item Return the final labels in $U$.
\end{steps}
\end{procedure}

For a DAG, a singleton leaf maintains the minimum of its current exits.
At a singleton root the answer is the target bit. The algorithm at the
root includes target removals in the new exit keys. In the recursive call for
a child's interior, all exit keys of that
child are held fixed.
Keeping an old cross arc as a temporary exit is valid even if its original
tail has become isolated by internal deletions. Its withdrawal will be
incorporated during the correction at the parent.

\begin{lemma}\label{lem:sweep}
Algorithm~\ref{alg:update} computes all final labels. Within one batch
the successive labels stored for a vertex at any fixed level are
nondecreasing, and there are $O(h+1)$ changes at that level. A vertex
with equal labels at the two batch boundaries undergoes no change there.
\end{lemma}
\begin{proof}
Induct on the height of $U$. The parallel calls give correct labels
for the modified interiors with the old exits. The only outstanding
changes to a child are increases of exit keys. Inducting in reverse
child order makes~\eqref{eq:base} final at the time of its correction.
\lemref{lem:unchanged} applies and \lemref{lem:project} gives the final
parent labels. A child with no changes to its projection or exits can be skipped
during the sweep. A child whose internal phase changed its projection must
send the change even if no exit key needs correction.

The internal phase only removes arcs with old exit costs held fixed.
Each correction increases exit keys or removes exits. Projection and appending a
fixed rank preserve weak order. Each correction stores only the resulting labels.
By induction the stored values
therefore lie in nondecreasing order between the old and final states.
At a given vertex there is at most one leaf update and at most
one correction by each ancestor. A correction recomputes descendant labels directly
by levels and never invokes another sweep. This proves the count and the
last assertion.
\end{proof}

\subsection{Bounding the Number of Label Changes}\label{sec:records}

Fix the update sequence independently of the private permutations.
Consider the fully updated states at batch boundaries, including the
initialization. For a nonroot block $A$ and a vertex $v\in A$, condition
on the permutations of the strict ancestors of $A$. The internal graphs
and base values in~\eqref{eq:base} are now fixed without using $\pi_A$.
In particular, a cross arc uses the exact parent label at its head,
independently of the ranks used to refine that label in the other child.

\begin{lemma}\label{lem:record}
During any interval of constant finite parent label at $v$, the number
of changes of $L_A(v)$ is $O(\log n)$ \whp, simultaneously for all such
intervals and vertices.
\end{lemma}
\begin{proof}
Let the parent label be $a$. The reachable exits with base $a$ only
disappear during the interval. Indeed, any exit reachable later was
reachable earlier. Its earlier base was at most its later one, and if
the earlier base had been strictly below $a$, projection would have given
a smaller parent value.

Order the $d$ initial candidates by decreasing last time present, breaking
ties independently of the ranks. Every subsequent minimum of the
surviving candidates is a record minimum of $\pi_A$ in this order.
The rank among the first $j$ candidates of the $j$th candidate is
uniform in $\{1,\ldots,j\}$, independently over $j$. One way to see this
is that the sequence of insertion positions specifies a unique permutation.
Writing $I_j$ for the indicator that the $j$th candidate is a
record minimum, the $I_j$ are independent and $\Pr[I_j=1]=1/j$.
For $R=\sum_j I_j$, Markov's inequality applied to $2^R$ gives
\begin{equation}\label{eq:record}
         \E[2^R]=\prod_{j=1}^d(1+1/j)=d+1,\qquad
         \Pr[R\ge t]\le(d+1)2^{-t}.
\end{equation}
The order and interval were fixed independently of $\pi_A$. Since
$d$ and the number of intervals under consideration are polynomial
in $n$, choosing $t$ a sufficiently large multiple of $\log(2n)$ and
taking a union bound proves the lemma.
\end{proof}

At each vertex the root bit changes at most once. If a parent label
changes $p$ times, it has at most $p+1$ constant intervals. Inside
finite intervals \lemref{lem:record} bounds the number of changes,
and an infinite parent value forces the child value to be infinite.
Counting the $p$ transitions separately gives $O((p+1)\log n)$
changes at the child \whp{} Induction gives $(C\log(2n))^{O(h)}$
changes per vertex at each level, for an absolute constant $C$ once
the failure probability is fixed. By \lemref{lem:sweep}, intermediate
changes multiply this bound by at most $O(h+1)$. A descendant label
recomputed on its intersection with $Z$ also changes, since its prefix
at the level of the correction changes. Thus every such recomputation
is charged to a label change.

\subsection{Handling SCC Splits}\label{sec:refine}

For a general digraph, each block consists of consecutive SCCs in a
topological order. A block is either permanent or a leaf consisting of
a single large SCC. A permanent block keeps its vertex set, even as its
children change. A large leaf is replaced when its SCC splits.

\paragraph{Construction.}
At a node $U$ of size $s>1$ to be partitioned, put
$T_U=\ceil{s/f}$. Compute an SCC order. Each SCC of size greater than
$T_U$ becomes a separate leaf. Within each intervening sequence of
smaller SCCs, greedily group consecutive SCCs into blocks of size at
most $T_U$, taking the longest possible next group at each step.
These blocks keep their vertex sets permanently. Recurse inside each
nonsingleton permanent block. The root is partitioned by this rule even
if the graph has just one SCC. In that case the one large leaf may
initially contain the entire root.

A split of a large leaf replaces it at its current position by the groups
of its new SCCs, with the same threshold $T_U$ at its parent. Use the
same grouping rule, and recurse within newly formed permanent blocks.
All other children keep their positions. A split inside a permanent
block is handled within it. This gives a valid order since a path cannot
leave a former SCC and return. In particular all projection and correction
arguments for a fixed hierarchy remain valid on the old blocks throughout
a batch.

\begin{lemma}\label{lem:children}
The height is $O(1+1/\delta)$. For every partitioned node $U$, the total
number of children ever created directly under $U$ is $O((\tau+1)f)$.
Each vertex belongs to $O((\tau+1)(1+1/\delta))$ blocks over the entire
sequence, counting new blocks after replacement.
\end{lemma}
\begin{proof}
Every permanent descent reduces the size from $s$ to at most $\ceil{s/f}$,
and a large leaf ends a descent. This proves the height bound. For a
fixed $U$, the sum of the sizes of large leaves split directly under it
is at most $s\tau$. A split requires a counted batch for each vertex
of the old SCC. Grouping a list of total size $v$ creates
$O(1+v/T_U)$ children, since two consecutive greedy groups in one run
have combined size greater than $T_U$, and the number of large SCCs
is at most $v/T_U$. In a replacement $v>T_U$, so the additive constant
is absorbed by the second term. Including the initial grouping gives
$O(1+(\tau+1)s/T_U)=O((\tau+1)f)$ children. A vertex enters at most
one permanent child of a fixed parent. Its large leaves there change
only at counted batches. Summing along the chain gives the last bound.
\end{proof}

\paragraph{Grouping components in parallel.}
Compute prefix sums of SCC sizes in each run. For every possible starting
index in a run find the end of the
maximal next group by binary search on the prefix sums. Map each starting
index to the first index after its group, using
an additional index at the end of the run. This gives a tree directed
toward the additional index. The path from the first index to the additional
index lists the group
starts, excluding the additional index itself.
An Euler tour and list ranking mark these starts in polylogarithmic depth.
Give each child an interval of
slots of length equal to its size inside the parent's $s$ slots. At
replacement divide its interval among the new children by prefix sums.
Only the first slot is needed for comparing positions.

\paragraph{Processing a batch.}
Keep the old hierarchy until all labels have been corrected. Identify
the old leaves with internal changes and recompute their SCCs in
parallel. For a changed large leaf use static minimum-label search with
the old boundary values during the internal phase. It can temporarily
contain many SCCs. An unchanged large leaf remains strongly connected,
so it can use a single minimum over its exits. A singleton is handled as
before. The ordinary corrections of \lemref{lem:unchanged} apply also
to a split leaf in the old hierarchy. All vertices of any one current SCC
have the same label at that level.

After all corrections, replace each split large leaf and initialize its
new subtrees from the top down with the final parent labels and fresh
independent permutations. The minimum at a parent depends on its internal graph and
its own exits, regardless of how the children subdivide it. Likewise an
arc from an unchanged sibling uses the parent label of its original head
even when that head belongs to a new child. Hence initialization neither
alters an ancestor's value nor forces a new correction to a sibling.
The additional processing of a changed leaf of size $z$ uses work
$\Ot_\delta(\vol(\text{leaf}))$ and depth $O_\delta(\Phi(z))$, including
initialization of its replacement subtree.

\paragraph{Changes across replacements.}
Fix the update sequence and the choices of SCC orders independently
of the private ranks. During the lifetime of a node, up to and including the last
correction before its retirement, its vertex set and set of possible
exits are fixed. Base values are nondecreasing. Conditional on strict ancestor
permutations, descendant replacements change neither these bases nor the
update sequence. Thus \lemref{lem:record} applies on each constant
parent interval in that lifetime. At a given level the number of such
intervals for a vertex is bounded by its parent changes plus the number
of blocks it enters there. By \lemref{lem:children} this addition is
polylogarithmic. The induction of \secref{sec:records} still gives only
polylogarithmically many changes at constant height. Creation costs are
charged separately. Within a batch \lemref{lem:sweep} is applied before
replacing the old leaves.

\subsection{Total Work and Depth Over All Batches}\label{sec:schedule}

\begin{proof}[Proof of \lemref{lem:dec}]
We first bound the total size of all searches. We then give a schedule
that bounds the sum of the depths of the successive rounds.

\paragraph{Notices and work.}
In each block maintain the lists of minimizing vertices, the occurrences
of each exit down its inheritance chain, and the incoming cross arcs for
each possible head at the relevant levels. A change of a head label sends
notices to the corresponding tails. For a correction on $Z$, inspect
only the initial incidences of $Z$ and the supplied changes. Changes in
nonminimizing exits are propagated as in \secref{sec:keys} and the
paragraph following \lemref{lem:unchanged}. Updating class lists,
including finding the vertices of $Z$, takes near-linear work in the
number of updated records and vertices retrieved.

The preceding bounds imply that, over all initializations, corrections,
and large leaves with internal changes, the sets $X$ of vertices scanned
for searches satisfy
\begin{equation}\label{eq:mass}
   \sum_X |X|=\Ot_\eta(n),\qquad
   \sum_X\vol(X)=\Ot_\eta(m+n).
\end{equation}
Indeed, at each level of its instance a vertex is scanned only for a
block creation, a label change, or an internal change of its old leaf.
Each happens only polylogarithmically many times per vertex. The two
sums follow by giving each vertex weight one and its initial incidence
volume, respectively. They apply also to collections by summing the
initial volumes over all lifetimes. Each change of a head label sends at most one notice per
incoming arc at each relevant level.
A notice about a boundary arc can propagate down the inheritance chain
even with no change of the minimizing exit, but the chain has constant
length. This charges all notice processing, along with the initial
deletion lists, to the same work bound.

\paragraph{Sweep order.}
For each parent keep a queue ordered by the first slots of its pending
children. Schedule only parents with nonempty queues. During the
internal calls keep their notices local. At a parent, first insert
children with changed projections or boundary changes. Process the
largest pending slot. Buffer notices to siblings until the projection of
the current child is final and combine notices by arc against the values
before the batch. Every newly notified sibling has a smaller slot, so
a slot is processed at most once in this sweep. Each round performs
one such step per active parent in parallel and compacts the lists of
active parents and instances. This costs work proportional to the actual
events up to polylogarithmic factors, plus polylogarithmic work per
ambient batch. In particular no product of the numbers of batches and
instances occurs.

\Needspace{13\baselineskip}
\paragraph{Parallel schedule.}
Prepare all changed old leaves concurrently. Proceed from the leaves
toward the roots in the old hierarchies by height, finishing the internal
calls of a parent before its sweep. By \lemref{lem:children} there are
$O((\tau+1)f)$ successive slots per parent. One correction uses at most
$h+1$ successive static labeling levels, with no further sweep. Finish
the batch with concurrent replacements and initialization of new
instances. The total number of sequential rounds over the collection is
\[
                         R=\Ot_\delta((b+1)n^\delta).
\]
This includes rounds devoted solely to list operations. For round $i$, let $z_i$
be the largest number of vertices in a static search during that round,
or zero if none. A maximum is charged to a search attaining it. Counting
at most $O_\delta(1)$ levels for each correction,
\eqref{eq:mass} gives $\sum_i z_i=\Ot_\delta(n)$. For $z_i=\Ot(n)$ the static search bound is
$\Ot_\rho(1+n^\rho\sqrt{z_i})$. Thus Cauchy--Schwarz gives, for each
fixed $\rho>0$,
\begin{align}
 D
 &\le \Ot_{\delta,\rho}\left(R+n^\rho\sum_{i=1}^R\sqrt{z_i}\right)
 \le \Ot_{\delta,\rho}\left(R+n^\rho\sqrt{R\sum_i z_i}\right)
       \notag\\
 &=\Ot_{\delta,\rho}\left((b+1)n^\delta+
           n^{1/2+\rho+\delta/2}\sqrt{b+1}\right).
 \label{eq:rounds}
\end{align}
Since $b\le n$, the first term is $O(n^{1/2+\delta}\sqrt{b+1})$ before
polylogarithmic factors. Choose $0<\delta,\rho<\min\{1,\eta/4\}$.
This leaves slack to absorb the logarithms. The size restriction on $b$
is relative to the ambient $n$, so smaller instances need no restriction
by their individual vertex counts. Together with~\eqref{eq:mass} this
proves the stated work and depth with high probability.
\end{proof}

\clearpage
\pdfbookmark[1]{References}{references}
\begingroup
\fontsize{9.5}{11.3}\selectfont
\setlength{\bibsep}{4pt plus .4pt minus .3pt}

\endgroup

\clearpage
\appendix

\section{Statement on the Use of AI}\label{sec:ai-use}
ChatGPT Astra 6.3 was used to assist with algorithm exploration, analysis, proof checking, and drafting and editing of the exposition. Codex was used separately to assist with drafting the mathematical exposition and checking references.

\section{Static Searches and Balanced Cycles}\label{app:static}

\subsection{Distances, Minimum Reachable Labels, and SCCs}

\begin{proof}[Proof of \lemref{lem:static}]
For (i), add a supersource with a unit arc to each source. Apply the
exact directed shortest path algorithm of~\citet[Theorem~1.2]{CF} with
unit arc weights and weight bound two. Subtract one from the distance
of each reachable original vertex to recover its distance from the source
set. For each finite nonzero distance choose an incoming arc from a
vertex of distance one less. Pointer jumping gives the requested path.

For (ii), retain the minimum label at each target vertex. With no
targets, assign $\infty$ everywhere. Otherwise divide the sorted
target list into halves and search backwards from the first half.
Every path to the first half stays inside the reached set. A vertex
outside cannot enter this set. Recurse on the two induced subgraphs with
their respective halves, dropping targets outside the current subgraph.
A single target needs one reverse search. The domains at each recursion
depth are disjoint, and there are $O(\log n)$ depths.

For (iii), write $r$ for the number of vertices in the current
recursive call. Solve constant-size instances directly. Otherwise sample
$\ceil{C\log(2n)}$ vertices independently and uniformly with replacement
and search in both directions from each. Intersecting the two search
results gives the SCC of a sample. For a sufficiently
large constant $C$, we hit every SCC of size at least $r/4$ \whp{} At the
same time, using the fraction of samples reached from each vertex, we
estimate all reachable set sizes to additive error $r/16$ by Hoeffding's
inequality. If a sampled SCC has size at least $r/4$, put the vertices
outside its reachable set first, then the SCC, then its proper descendants.
Recurse on the first and last parts, each of size at most $3r/4$.

If no sampled SCC has size at least $r/4$, the sampling guarantee
implies that every SCC has fewer than $r/4$ vertices.
In any topological order of the SCCs the shortest suffix of size at least
$r/4$ has size less than $r/2$. Every vertex of this suffix has estimated
reachable set size at
most $9r/16$. List all vertices of the subproblem satisfying this
inequality in any order. By
binary search and multisource reachability find the shortest prefix whose
reachable union has size at least $r/4$. Its last vertex adds at most
$10r/16$ vertices, so the union has size at most $7r/8$. It is forward
closed. Put its complement first and recurse in parallel on the two parts.
The algorithm uses only the estimates and the prefix searches.
The topological order certifies that such a prefix exists. Disjointness at
each depth and geometric shrinkage prove the
bounds. Use fresh samples in each recursive call.
\end{proof}

\paragraph{Certifying static searches.}
To achieve the failure bound in terms of $n$ even in small subgraphs,
run independent copies of the shortest path algorithm within the stated
work and depth bounds. With the supersource still present,
check that it has distance zero, all other
labels are positive integers or $\infty$, every arc $(u,v)$ satisfies
$\dist(v)\le \dist(u)+1$, and every finite non-source label has a
predecessor at distance one less. In particular, the arc test rejects an arc from a
finite label to $\infty$. These conditions certify the distances, so
$O(\log n)$ copies suffice. All other sampling bounds use $\log(2n)$. The
coupling with adaptive calls is given in \secref{sec:randomness}.

\subsection{Balanced Cycles}

\begin{proof}[Proof of \lemref{lem:close}]
If $X$ is balanced, return the empty set. Otherwise, take the shortest
prefix of $P$ that suffices together with $X$, then the shortest suffix of
that prefix that still suffices. Both tests are monotone. Let $I$ be the
resulting interval. Neither endpoint can be omitted. Indeed, omitting
the last endpoint already failed before shortening from the front, and
restoring more vertices cannot make a large SCC smaller.

If $I$ consists of one vertex, use it. Otherwise write $x,y$ for its first
and last vertices and $H'=H-X-I$. Restoring just $x$ creates an SCC of size
greater than $|V(H)|/2$ containing $x$. Restoring just $y$ does the same for
$y$. These two vertex sets meet in $H'$. Hence $y$ can reach $x$ with
interior in $H'$. A simple such path closes $I$ to a cycle. Deleting the
extra vertices preserves balance. The threshold throughout is half the
size of $H$, including the vertices of $X$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ordinary}]
Run a DFS whose stack operations are sequential, updating all affected
adjacency lists in parallel after each discovery. Keep ordered
sets of outgoing arcs to undiscovered vertices. Delete all arcs into a newly
discovered vertex from these sets in parallel. Each arc is deleted once
and there are at most $2r$ stack operations. In the DFS tree start at the
root and follow the child with subtree size greater than $r/2$ as long as
one exists. The subtrees left off the path have size at most $r/2$.
By \lemref{lem:dfs}, arcs between them go only to earlier subtrees, so the
path is balanced. Apply \lemref{lem:close} with $X=\varnothing$ and use
\lemref{lem:static}.
\end{proof}

\section{DFS with Small Strongly Connected Components}\label{app:small}

We prove \lemref{lem:small} using the cycle separator method
of~\citet{AAK}. The algorithm estimates the sizes of reachable sets
by sampling. A small increase in the selection threshold at each
iteration ensures a factor-two decrease in the selected SCC size
despite the estimation error.

\subsection{Partitioning the Graph After a Path}

In a rooted subproblem, take a simple directed path $P$ from the root
as the first descent of the DFS. Order the arcs from $P$
to the remaining graph by decreasing depth of the tail on $P$, breaking
ties by identifiers. Assign each remaining vertex to the first arc whose
head reaches it in that graph, as in~\eqref{eq:attach}. The last contact with
$P$ on any path from the root to the vertex
shows that its assignment exists.
Every nonempty class is rooted at the corresponding head, and that head
reaches all vertices of its class inside the class. An earlier class
cannot send an arc to a later class. These statements follow by the
minimum-label argument of \lemref{lem:complete}. Attach the rooted DFS
trees in order at each tail, after its child on $P$ if any. The ordering
of the tails and \lemref{lem:dfs} show that this is a valid DFS tree.
All classes can be found by a single application of
\lemref{lem:static}(ii) in the reversed graph.

\subsection{Selecting a Strongly Connected Component}

Consider a recursive call on $r>1$ vertices. Keep $r$ fixed during this
call. All vertices of its graph are reachable from its root. Put
\[
       J_r=2+\ceil{\log r},\qquad
       \xi=\frac{1}{32J_r},\qquad t_i=\frac12+3i\xi .
\]
Initially $i=0$ and the only remaining subproblem is the whole graph.
If no remaining subproblem has more than $(t_i+\xi)r$ vertices, finish
the call by recursing concurrently on all remaining subproblems.
Otherwise let $U$ be the unique larger subproblem. Its root reaches
all of $U$.

For each SCC $C$ of $U$, let $R(C)$ be the number of vertices of $U$
reachable from $C$, including $C$. To estimate these numbers, take
$O(\xi^{-2}\log(2n))$ independent uniform samples in $U$, perform reverse
reachability from each sample, and for each SCC multiply the fraction of
samples reachable from
that SCC by $|U|$. With high probability all estimates differ from the
true values by at most $\xi r$. This follows by Hoeffding's inequality
and a union bound. Fresh samples give the same estimate conditional on
earlier choices.

Take the last SCC $C$ in topological order with estimate at least $t_i r$.
The root SCC qualifies because its estimate is exactly $|U|$.
When all estimates are accurate,
\begin{equation}\label{eq:descendants}
  R(C)\ge (t_i-\xi)r,\qquad
  R(C')\le (t_i+\xi)r\quad
    \text{for every proper descendant $C'$ of $C$}.
\end{equation}
Compute a balanced cycle in $C$ by Corollary~\ref{cor:ordinary}.
Find a path from the root of $U$ to the cycle, stopping at first contact,
and continue around the cycle without closing it. Apply the partition of
the preceding subsection to the resulting path $P$ in $U$. Keep the other
subproblems, increase $i$ by one, and repeat.

\subsection{Depth of the Recursion}

\begin{lemma}\label{lem:pivot}
If a next selection takes place in this call, the next selected SCC is
contained in $C-V(P)$ and has size at most $|C|/2$.
\end{lemma}
\begin{proof}
Every vertex reachable from $C$ outside $P$ is assigned to an arc with
tail in $C$. Indeed, take a path from the first vertex in $P\cap C$ to
the vertex and consider its last contact with $P$. It cannot return to
a strictly preceding SCC. The arcs with tail in $C$ precede every arc
with tail in the part of $P$ before $C$.

Consequently a class assigned to the part of $P$ preceding $C$ has
size at most $r-R(C)\le(1-t_i+\xi)r\le(t_i+\xi)r$. A class rooted in a
proper descendant of $C$ has size at most $(t_i+\xi)r$ by
\eqref{eq:descendants}. The other subproblems retained from the previous
step satisfy the same upper bound. Any subproblem requiring the next
selection therefore has its root in $C-V(P)$ and consists only of
vertices originally reachable from $C$.

A proper descendant of $C$ cannot contain a qualifying SCC for the next
selection. Reachable sets only shrink under restriction, and
$t_{i+1}-\xi=t_i+2\xi>t_i+\xi$. Thus the next selected SCC lies in
$C-V(P)$. This graph omits the balanced cycle of $C$, so its SCCs have
size at most $|C|/2$.
\end{proof}

\begin{proof}[Proof of \lemref{lem:small}]
By \lemref{lem:pivot} there are at most $1+\ceil{\log r}$ selections.
For every index used, $i<J_r$ and
$t_i+\xi\le 1/2+3J_r\xi=19/32<2/3$. Thus each recursive subproblem
has size less than $2r/3$. Singletons are immediate. Correctness follows by
induction from the path partition. At each recursion depth and iteration
the current graphs are disjoint. There are polylogarithmically many
searches per graph and every selected SCC has size at most $2B$.
The only step using depth linear in an SCC size up to logarithmic factors
is Corollary~\ref{cor:ordinary}. All remaining steps use the static
searches in \lemref{lem:static} and parallel operations on disjoint
vertex and arc lists. This proves the work and depth bounds.
\end{proof}

\clearpage
\section{Reporting Paths in the Successor Forest}\label{app:forest}

We prove \lemref{lem:report} using the deterministic batch-dynamic
rake-compress tree (RC tree) of Anderson and
Blelloch~\citep[full version, Theorem~1 and Section~2.5]{AB}. For a
bounded-degree forest the data structure maintains a balanced
contraction tree in polylogarithmic depth and work near-linear in
the number of edge changes. We reduce the degree of the successor
forest, then extract a path from the contraction tree. For related
path reporting by tree contraction, see~\citet[Lemma~6.3]{GGQ}.

\subsection{Reducing the Degree}

Allocate $N$ identifiers for possible logical records, including the
common root. Across the collection $N=\Ot(n)$ suffices, since SCCs can
use identifiers of their vertices within each graph copy. For each
record $v$ represent its incoming edges by a binary trie of the
identifiers of their sources. All identifiers have length $\ceil{\log(2N)}$
bits. Keep only occupied prefixes and identify the trie
root with $v$. Replace each link $u\to v$ by a link from $u$ to its leaf
in the trie at $v$ and direct the trie edges toward $v$. Do this also
at the common root. The expanded graph is a forest since contracting
each trie recovers the original forest. Every vertex has at most two
incoming edges and one outgoing edge.

For a batch of $k$ changes, sort the affected prefixes by destination
and prefix, and combine the count changes. Create or remove a trie node
only when its count crosses zero. The number of prefix records examined
is $O(k\log(2N))$. A dictionary of occupied prefixes and a list of free
identifiers require $O(N\log(2N))$ slots, allowing a constant factor for
the batch. Cut edges absent in the new forest first, then link the new
edges. All intermediate graphs are forests. The dictionary operations
and RC tree updates have $\Ot(k+1)$ work and polylogarithmic depth.

\subsection{Extracting a Path}

A merge in the RC tree joins a constant number of clusters at a
representative vertex. Each cluster has at most two boundary vertices.
Store parent pointers at cluster links, updating them when the cluster
is replaced. To report the path between two vertices, first find their
ancestor chains in the RC tree. Start with the root cluster of the common
component. If both endpoints belong to one child cluster, descend
there. Otherwise split the path at the representative into the required
subpaths, suppressing pieces of length zero. A boundary vertex other
than the representative identifies its unique incident child. For an
interior endpoint use its stored ancestor chain. When an endpoint is
the representative only the child containing the other endpoint is
needed.

Expand the nonempty pieces in parallel at each level. Each such piece
contains an edge of the desired path, and at a fixed level these edge
sets are disjoint. For $d'$ expanded edges the work is
$O((d'+1)\log(2N))$ and the depth is polylogarithmic. List ranking gives
the order of the edges. Suppress the trie vertices and retain the
original entry and arc data. Since $d'=O(d\log(2N))$ for $d$ logical
edges, the bounds in \lemref{lem:report} follow.

\end{document}